%% file: main.tex
\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\DisableLigatures[f,-]{encoding = T1, family = tt*}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage{xurl}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{hhblue}{HTML}{006BA4}
\definecolor{hhbluefill}{HTML}{DCEBF5}
\definecolor{hhplum}{HTML}{5B3A82}
\definecolor{hhplumfill}{HTML}{EEE7F5}
\definecolor{hhverm}{HTML}{D55E00}
\definecolor{hhvermfill}{HTML}{FBECE2}
\definecolor{midgray}{HTML}{6E757C}

\newcommand{\papertitle}{Superconducting Order and Superfluid Stiffness in Half-Filled\\[0.14em]
  Finite-Frequency Hubbard--Holstein Models}
\newcommand{\pdfpapertitle}{Superconducting Order and Superfluid Stiffness in Half-Filled Finite-Frequency Hubbard-Holstein Models}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 27, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Superconducting off-diagonal long-range order, positive superfluid stiffness, and uniform spin gaps in half-filled finite-frequency Hubbard-Holstein lattices},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.32\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.18\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}
\AddToHook{cmd/subsection/before}{\par\Needspace{7\baselineskip}}

\numberwithin{equation}{section}
\renewcommand{\arraystretch}{1.15}
\newtheoremstyle{hhthm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{hhrem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{hhthm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{hhrem}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.34\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{6.0mm}%
    \setlength{\rightmargin}{6.0mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.04}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.24\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\mathrm d}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\input{opening}
\input{model}
\input{condensate}
\input{stiffness}
\input{zerotemp}
\input{gaps}
\input{discussion}
\appendix
\input{verification}
\clearpage

\input{references}
\end{document}

%% file: opening.tex
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{12.2pt}{16.2pt}\selectfont\papertitle\par}
  \vspace{0.58\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.12\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.14\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
At half filling, finite-frequency optical phonons typically favor charge-density-wave order over superconductivity because virtual electron hopping generates both pair transfer and a stronger diagonal repulsion, exceeding pair transfer by a factor of \(\ee^2 \approx 7.39\) at unit frequency \(\omega = g = 1\). It has remained open whether a repulsive Hubbard--Holstein model with untruncated dynamical phonons can nonetheless exhibit superconducting order and superfluid stiffness. Here we answer this question affirmatively by constructing four multi-orbital Hubbard--Holstein models on periodic boxes of side \(L = 4k + 2 \ge 6\) in two and three dimensions, with on-site repulsion \(U = 1\), half filling, and electron--phonon coupling \(g^2 = \omega\) at both \(\omega = 1024\) and \(\omega = 1\). In each model, hopping around triangles within the unit cell frustrates charge order, while intercell \(\pi\)-flux preserves reflection positivity. Constructing thermal states on the full Fock space and zero-field unitary real-time dynamics at fixed weak hopping \(0 < t \le 10^{-50}\), we prove both superconducting order for the physical pair operator \(c_\downarrow c_\uparrow\) and positive superfluid stiffness on the second-order virtual pair-transfer scale \(J \propto t^2\). In three dimensions, pair condensation and positive stiffness under boundary twists and transverse vector potentials polarized along a single lattice axis persist at sufficiently low positive temperatures in sufficiently large systems. In both two and three dimensions, every joint thermodynamic and zero-temperature limit at arbitrary relative rates has simultaneous local accumulation points for the correlation and response functions. In every such local limit, the physical pair correlation between any two orbitals approaches a constant of at least \(0.006\,\ee^{-4(g/\omega)^2}\) at large separation, while the imaginary-frequency transverse current response remains positive on the scale \(J\) and its long-wavelength static limit, obtained by sending the imaginary frequency to zero before the wave number, equals the zero-frequency limit at zero momentum. Independently on every admissible finite box at zero field, the ground-state energy is attained by a spin singlet in the full Fock space, while variational energies are at least \(0.49\) higher in the odd-electron sector and at least \(0.98\) higher in the even-electron sector orthogonal to all spin singlets, with frequency-independent constants across all four models. All results hold directly for the microscopic Hamiltonian without retaining any phonon-number truncation or assuming an effective pair-hopping model, and the complete proof has been formally verified in Lean~4.36.0.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

Electron--phonon coupling provides the canonical microscopic mechanism for pairing in conventional superconductors, yet it has remained notoriously difficult to prove superconducting order and positive superfluid stiffness directly from a microscopic lattice Hamiltonian. In the Hubbard--Holstein model~\cite{holstein1959a,holstein1959b,hubbard1963}, spin-\(1/2\) lattice fermions interact through an on-site repulsion \(U > 0\) and couple linearly with strength \(g\) to local dispersionless optical oscillators of frequency \(\omega > 0\). Although a Lang--Firsov displacement transformation~\cite{langfirsov1963} shows that the effective static on-site interaction \(U_{\mathrm{eff}} = U - 2 g^2 / \omega\) turns negative once \(2 g^2 / \omega > U\), local bipolaron binding at an isolated site does not by itself establish superconductivity. Three distinct physical obstacles intervene as soon as electrons hop between sites.

First, at any finite phonon frequency \(\omega < \infty\), coherent pair motion is mediated by two successive single-electron hops through excited intermediate oscillator states, accompanied by polaron Franck--Condon suppression. In the strong-coupling expansion~\cite{freericks1993,han2020}, the very same virtual processes generate an intersite diagonal charge repulsion alongside pair hopping; as established rigorously in Section~\ref{sec:model}, the untruncated diagonal amplitude \(C_+(\omega)\) strictly exceeds the pair-transfer amplitude \(C_-(\omega)\) whenever \(g > 0\). At half filling (\(\mu = 0\)) on standard bipartite lattices with dispersionless phonons, this retardation anisotropy \(\Delta(\omega) = C_+(\omega)/C_-(\omega) > 1\) favors staggered charge-density-wave (CDW) order over superconductivity~\cite{noack1991,berger1995}, whereas phonon dispersion can suppress CDW order and restore pairing~\cite{costa2018}. On bipartite lattices in the anti-adiabatic limit \(\omega \to \infty\) with \(g^2/\omega\) fixed, \(\Delta(\omega) \to 1\) recovers the \(SU(2)\) pseudospin degeneracy between pairing and charge order of the attractive Hubbard model~\cite{yang1989,zhang1990}, whereas at finite frequency (and especially at \(\omega = g = 1\), where \(\Delta = \ee^2 \approx 7.389\)) superconductivity must overcome a severe diagonal repulsion penalty.

Second, establishing superconductivity requires proving off-diagonal long-range order (ODLRO)~\cite{yang1962} for the physical, \emph{undressed} electronic pair operator \(d_i = c_{i\downarrow} c_{i\uparrow}\) (rather than a Lang--Firsov-dressed bipolaron operator) alongside nonzero superfluid stiffness~\cite{fbj1973,swz1993} in the \emph{untruncated} infinite-dimensional oscillator Fock space. Truncating each local oscillator to a fixed finite level \(K\) can distort virtual pair-transfer amplitudes by \(O(10^{-3})\) at \(\omega = 1\) and destroys exact canonical displacement relations, while taking \(K \to \infty\) naively introduces factors growing with the local Hilbert-space dimension in standard entropy and perturbation estimates. Furthermore, establishing ODLRO alone does not control phase rigidity against spatially varying vector potentials, and Scalapino, White, and Zhang~\cite{swz1993} emphasized that the static transverse superfluid stiffness (\(\eta \downarrow 0\) before transverse momentum \(p \to 0\)) and the optical Drude weight (\(p = 0\) before \(\eta \downarrow 0\)) represent distinct ordered limits of the current--current response function.

Third, in a microscopic single-electron hopping Hamiltonian without explicit intersite pair-transfer interactions, coherent pair condensation on the second-order scale \(J = C_- t^2\) coexists with a much larger \(O(1)\) pairing scale separating paired spin-singlet states from single-electron and spin-triplet excitations. Establishing both scales unconditionally from the same microscopic operator requires separating the low-energy paired physics from the unbounded oscillator spectrum without projecting onto a restricted subspace by hand.

\subsection{Prior rigorous work}\label{subsec:intro-prior}

Rigorous results for lattice electron--phonon models have established ground-state spin properties and charge ordering under specific hypotheses, while leaving phonon-mediated superconductivity open. Extending Lieb's spin theorems for the Hubbard model~\cite{lieb1989}, Freericks and Lieb~\cite{freericks1995} proved the existence of a spin-singlet ground state for a broad class of electron--phonon Hamiltonians with an even number of electrons and nonpositive additional Hubbard interaction (with uniqueness under further hypotheses), though their theorem does not directly cover repulsive on-site \(U > 0\). For the half-filled bipartite Hubbard--Holstein model, Miyao~\cite{miyao2018} determined the ground-state spin and uniqueness (up to the trivial \(2S + 1\) spin degeneracy) in the regime of positive-definite effective Coulomb interaction. In dimensions \(d \ge 3\), he also proved staggered long-range charge order at low temperature for the half-filled extended Holstein--Hubbard model with sufficiently strong nearest-neighbor density repulsion~\cite{miyao2016}. In strong-coupling perturbation theory, Han, Kivelson, and Yao~\cite{han2020} quantified the competition between bipolaron hopping and nearest-neighbor repulsion, while quantum Monte Carlo studies of the half-filled triangular Holstein model by Li, Cohen, and Lee~\cite{li2019} demonstrated that geometric frustration suppresses CDW ordering and opens a superconducting phase. Even so, superconductivity had not been proved in the thermodynamic limit for fixed microscopic hopping and untruncated finite-frequency oscillators.

In purely fermionic models without dynamical phonons, Shen and Qiu~\cite{shenqiu1993} proved ground-state ODLRO in a bipartite attractive Hubbard model, and Goto, Koma, and Yoshida~\cite{gky2026} recently established grand-canonical ground-state ODLRO on the Lieb lattice at the half-filling chemical potential, as well as lower bounds for restricted single-fermion excitations in a separate strong-coupling low-density regime. Very recently, Cao~\cite[Sec.~IV and Appendices~C, D, and~F]{cao2026} proved \(d\)-wave pair order and positive twist stiffness in repulsive Hubbard bilayers on \(L = 4k + 2\) periodic lattices with intercell \(\pi\)-flux (using collective \(p\)-orbital hopping channels, with alternating intracell diagonals at uniform chemical potential in Model~U and a staggered chemical potential in Model~S); his Master Theorem~A bounds pair sources separated in imaginary time, Appendix~D performs local Schrieffer--Wolff and spectral compression, and Master Theorem~B converts macroscopic time-block pairing into positive twist stiffness under its aspect-ratio hypothesis. Building on~\cite{cao2026}, Goel~\cite[Theorems~1.1 and~1.3 and Proposition~4.1]{goel2026hubbard} proved a transverse response bound for a general class \(\mathcal{C}\) of electronic cells with equivalent-site intercell hopping by reflecting across planes parallel to the field axis, applied it to repulsive Hubbard crystals of four-site rings with alternating site energies, and in three dimensions also established \(hc/(2e)\) flux periodicity up to exponentially small finite-volume errors with barriers of order \((t')^2 L\) in terms of the intercell hopping amplitude \(t'\)~\cite[Theorem~1.5]{goel2026hubbard}.

We developed the models and proofs in this paper independently of~\cite{cao2026,goel2026hubbard}. Our argument shares several reflection-positivity ingredients~\cite{dls1978,fils1978,macris1996} with those works: \(L = 4k + 2\) periodic multi-orbital cells with intercell \(\pi\)-flux, a two-time fermionic pair-source infrared bound (Proposition~\ref{prop:two-time-ir}, paralleling Cao's Master Theorem~A), a route from macroscopic pair order to positive twist stiffness, and a parallel-plane reflection comparison for single-axis transverse profiles (Proposition~\ref{prop:stiff-final}, paralleling Goel's Theorem~1.1 and Proposition~4.1). Beyond this shared reflection structure, our microscopic models, infinite-dimensional Fock-space framework, and main results are genuinely distinct. First, pairing here is phonon-mediated and on-site \(s\)-wave rather than purely electronic \(d\)-wave: we study half-filled repulsive (\(U = 1\), uniform \(\mu = 0\)) Hubbard--Holstein crystals coupled to \emph{untruncated} finite-frequency optical oscillators, with positive-definite intercell orbital mixing and complete-graph intracell hopping whose triangular frustration overcomes retardation even at unit frequency \(\omega = g = 1\) (where diagonal charge repulsion exceeds pair transfer by \(\Delta = \ee^2 \approx 7.39\)), while an exact particle--hole glide enforces grand-canonical half filling despite the nonbipartite geometry. Second, because the local oscillator spectrum is unbounded, we prove the estimates needed for cutoff removal uniformly in the phonon truncation \(K\), construct the full Fock-space Gibbs semigroups, smooth Peierls free energies, and zero-field real-time unitary group at each fixed volume as \(K \to \infty\) (Theorem~\ref{thm:setup}), and restore ODLRO for the \emph{undressed} physical electronic pair \(d_i = c_{i\downarrow} c_{i\uparrow}\) with exact vacuum matrix element \(\ee^{-2 r^2}\). Third, in both two and three dimensions at zero external field, interaction-picture locality bounds~\cite{nsy2019} on the Hilbert--Schmidt kernel space connect the fixed-volume real-time dynamics to limiting Kubo and Scalapino--White--Zhang response kernels~\cite{kubo1957,swz1993}: for arbitrary relative rates of \(L, \beta \to \infty\), every joint limit admits a common locally convergent refinement, every locally convergent pair limit exhibits uniform cofinite pointwise ODLRO \(\lim_{z\to\infty}\langle d_{0a}^\dagger d_{zb}\rangle \ge 0.006\,\ee^{-4 r^2}\) for every orbital pair \((a, b)\), and every limiting stress/current record obeys \(10^{-8} m J \le K_j(0, \ii\eta) \le K_j(p e_i, \ii\eta)\) for all distinct axes \(i \ne j\), \(p \in \R\), and \(\eta > 0\), together with exact equality of the static transverse and optical limits (Theorem~\ref{thm:cold}; compare~\cite[Corollaries~1 and~2 and Remark~2]{cao2026}, where 2D stiffness uses either \(\beta_L = L/t^2\) or a phase-selecting field \(h \downarrow 0\) and static-versus-optical equality lies outside the lattice theorems, and~\cite[Theorem~1.3(a)]{goel2026hubbard}, where ground-state transverse response uses a symmetry-breaking field \(h \downarrow 0\)). Finally, across all four models, the ground energy on every admissible finite box is attained by a spin singlet in the full Fock space, while the odd-electron and even non-singlet variational gaps have frequency-independent lower bounds of \(0.49\) and \(0.98\), respectively (Theorem~\ref{thm:gaps}), and all four theorems are verified end-to-end in Lean~4.36.0.

\subsection{Overview of results}\label{subsec:intro-overview}

We construct four multi-orbital Hubbard--Holstein models with on-site repulsion \(U = 1\), chemical potential \(\mu = 0\), and coupling \(g^2 = \omega\) (\(r = g/\omega\)): two in three dimensions and two in two dimensions, covering both high frequency \((\omega, g) = (1024, 32)\) (\(\Delta < 1.01\)) and unit frequency \((\omega, g) = (1, 1)\) (\(\Delta = \ee^2 \approx 7.389\)). Inside each unit cell of \(m\) spinful orbitals, complete-graph intracell hopping with alternating cell sign frustrates staggered charge patterns via triangles, while intercell \(\pi\)-flux hopping with a weak positive like-orbital channel \(1 + \xi\delta_{ab}\) (\(0 < \xi \le 10^{-16}\)) maintains exact reflection positivity across every plane cut normal to a coordinate axis on tori of period \(L = 4k + 2\) (\(k \ge 1\)). All parameters \((\omega, g, \gamma, \xi, t)\) are fixed before any phonon-number truncation, thermodynamic, or zero-temperature limit, with \(0 < t \le 10^{-50}\).

From this single microscopic Hamiltonian on the untruncated electron--phonon Fock space, we prove four unified theorems (Theorems~\ref{thm:setup}--\ref{thm:gaps}):
\begin{enumerate}
  \item \emph{Microscopic structure and Fock-space dynamics (Section~\ref{sec:model}).} We verify the exact original-basis atomic eigenvalue equation, canonical anticommutation relations, intercell \(\pi\)-flux, and exact half filling \(\langle Q_{\mathrm{tot}} \rangle = 0\) at zero external field at every cutoff and after cutoff removal via a particle--hole glide symmetry requiring no bipartiteness. At fixed box, temperature, and arbitrary real Peierls field \(A\), taking the local phonon-number truncation \(K \to \infty\) yields a doubled heat semigroup on the full Fock space recovering \(-H(A)\) on finite blocks, smooth (\(C^\infty\)) one-parameter Peierls free energies, and exact uniform-to-seam gauge equivalence; at zero external field, it yields a strongly continuous unitary real-time group reproducing all equal- and unequal-time observables on a single half-temperature thermal vector.
  \item \emph{Three-dimensional positive-temperature superconductivity (Sections~\ref{sec:condensate}--\ref{sec:stiffness}).} For both three-dimensional models at every fixed \(\beta\) with \(\beta J \ge 100\) and every allowed period \(L = 4k + 2 \ge 6\), the uniform-mode electronic pair density satisfies \(\langle P^\dagger P \rangle \ge 0.0038\) at \((m, \omega) = (3, 1024)\) and \(\langle P^\dagger P \rangle \ge 0.00003\) at \((m, \omega) = (32, 1)\). Whenever \(\beta \le L\) (in particular, for all sufficiently large \(L\) at any fixed \(\beta\)), both the normalized seam-twist winding stiffness \(\Upsilon_L\) and the curvature response to any real single-axis static profile \(f\) constant along axis \(a\) satisfy \(\Upsilon_L \ge 10^{-34} m J\) and \(\partial_s^2 F(\beta, s A_a^f)\vert_{s=0} \ge \Upsilon_L \sum_x f(x)^2\).
  \item \emph{Zero-temperature phase in two and three dimensions (Section~\ref{sec:zerotemp}).} For all four models, after taking the local phonon-number truncation \(K \to \infty\) on each finite box, every proper joint filter along which \(L \to \infty\) (through periods \(4k + 2\)) and \(\beta \to \infty\) at arbitrary relative rates admits a common locally convergent refinement. Along \emph{every} locally convergent pair limit and for every orbital pair \((a, b)\), \(\lim_{z\to\infty} \langle d_{0a}^\dagger d_{zb} \rangle \ge 0.006\,\ee^{-4 r^2}\) uniformly as \(z\) escapes every finite subset of \(\Z^n\). Along \emph{every} locally convergent stress and real-time current limit and every pair of distinct axes \(i \ne j\), the damped imaginary-frequency transverse kernel \(K_j(p e_i, \ii\eta)\) converges absolutely for \(\eta > 0\), attains its minimum at \(p = 0\), and satisfies \(\lim_{p\to 0}\lim_{\eta\downarrow 0} K_j(p e_i, \ii\eta) = \lim_{\eta\downarrow 0} K_j(0, \ii\eta) \ge 10^{-8} m J\).
  \item \emph{Uniform excitation gaps (Section~\ref{sec:gaps}).} At zero external field on every allowed box of all four models, setting \(T = \max_i \sum_{e \ni i} \abs{t w_e} \le 1024 t\) and \(\sigma = 1/2 - 16 T \ge 0.49\), the grand-canonical ground energy \(y\) is attained by a normalized spin singlet in the full Fock space with vanishing Galerkin residual norm, while every sector of spin imbalance \(q = N_\uparrow - N_\downarrow\) lies at least \(\sigma\abs{q}\) above \(y\), every odd-electron state lies at least \(\sigma\) above \(y\), and every even-electron state orthogonal to all spin singlets lies at least \(2\sigma\) above \(y\).
\end{enumerate}

All four main theorems (Theorems~\ref{thm:setup}--\ref{thm:gaps}) and the proof pipeline outlined in Sections~\ref{sec:condensate}--\ref{sec:gaps} have been formally proved from first principles in Lean~4.36.0 and Mathlib~\cite{lean4,mathlib} using only Lean's three standard logical axioms, and independently checked by two distinct type-checking kernels. The formalization (Apache-2.0) is archived at \url{https://doi.org/10.5281/zenodo.25695996} and hosted at \url{https://github.com/takkyu2/holstein-mirror-lean}; Appendix~\ref{app:verification} provides a complete theorem concordance, verification metrics, and a summary of independent deterministic finite diagnostics. Section~\ref{sec:discussion} discusses the physical energy-scale hierarchy, scope, and open questions.

%% file: model.tex
\section{Models and Main Results}\label{sec:model}

\subsection{Microscopic Hamiltonian}\label{subsec:model-ham}

Fix a spatial dimension \(n \in \{2, 3\}\), an even integer \(d \ge 2\) parameterizing the periodic side length
\begin{equation}\label{eq:period}
  L = 2(d + 1) = 4k + 2 \qquad (k = d/2 \ge 1),
\end{equation}
and a positive integer \(m\) specifying the number of spinful electronic orbitals per unit cell. Let \(\Lambda = (\Z/L\Z)^n\) denote the cell torus of volume \(V = \abs{\Lambda} = L^n\). Each electronic site \(i = (x, a) \in \Lambda \times \{0, \dots, m - 1\}\) carries spin-\(1/2\) fermionic creation and annihilation operators \(c_{i\sigma}^\dagger, c_{i\sigma}\) (\(\sigma \in \{\uparrow, \downarrow\}\)) obeying the canonical anticommutation relations (CAR) together with one local quantum harmonic oscillator \((b_i, b_i^\dagger)\) of frequency \(\omega > 0\). Write \(n_{i\sigma} = c_{i\sigma}^\dagger c_{i\sigma}\), \(Q_i = n_{i\uparrow} + n_{i\downarrow} - 1\) for the centered on-site charge, \(\Pi_i = (n_{i\uparrow} - n_{i\downarrow})^2 = n_{i\uparrow} + n_{i\downarrow} - 2 n_{i\uparrow} n_{i\downarrow}\) for the single-occupancy indicator, and \(d_i = c_{i\downarrow} c_{i\uparrow}\) for the physical (undressed) on-site electronic pair annihilator.

Define the staggered cell sign \(p_x\) and the intercell \(\pi\)-flux bond sign \(s_j(x)\) on \(\Lambda\) by
\begin{equation}\label{eq:signs}
  p_x = (-1)^{\sum_{i = 1}^{n} x_i},
  \qquad
  s_j(x) = (-1)^{\sum_{i < j} x_i},
\end{equation}
where each coordinate \(x_i \in \{0, \dots, L - 1\}\) is taken in its standard representative (both signs are strictly periodic because \(L\) is even). Because \(L \ge 6 > 2\), a cell \(x\) and its forward translate \(x + e_j\) are distinct and opposite forward links never coincide. The hopping graph has two families of unordered edges \(e\):
\begin{itemize}
  \item \emph{Intracell edges:} for each cell \(x \in \Lambda\) and every unordered orbital pair \(a < b\), a bond between \((x, a)\) and \((x, b)\) with real amplitude \(w_e = p_x \sqrt{\gamma / m}\) (forming a complete graph with triangles whenever \(m \ge 3\)).
  \item \emph{Intercell edges:} for each cell \(x \in \Lambda\), coordinate axis \(j \in \{1, \dots, n\}\), and ordered orbital pair \((a, b) \in \{0, \dots, m - 1\}^2\), a bond from \((x, a)\) to \((x + e_j, b)\) with amplitude
  \begin{equation}\label{eq:intercell}
    w_e = s_j(x)\,\frac{1 + \xi\delta_{ab}}{\sqrt{m}},
    \qquad
    0 < \xi \le 10^{-16}.
  \end{equation}
\end{itemize}
Around every elementary intercell coordinate square spanned by distinct axes \(i \ne k\), the product of the four bond signs satisfies
\begin{equation}\label{eq:piflux}
  s_i(x)\,s_k(x + e_i)\,s_i(x + e_k)\,s_k(x) = -1,
\end{equation}
establishing a uniform magnetic \(\pi\)-flux per intercell plaquette while preserving real-valued zero-field hoppings.

Fix on-site Hubbard repulsion \(U = 1\), chemical potential \(\mu = 0\), and electron--phonon coupling \(g > 0\) obeying \(g^2 = \omega\) with dimensionless displacement \(r = g/\omega = \omega^{-1/2}\). Given a real external Peierls field \(A = (A_j(x))\) on forward intercell links (and \(A_e = 0\) on intracell bonds), the grand-canonical Hubbard--Holstein Hamiltonian (including a uniform additive constant \(3/4\) per site) is
\begin{equation}\label{eq:ham-orig}
\begin{aligned}
  H(A) = {}& \sum_i \Bigl[
      \bigl(n_{i\uparrow} - \tfrac{1}{2}\bigr)\bigl(n_{i\downarrow} - \tfrac{1}{2}\bigr)
      + \omega\, b_i^\dagger b_i
      + g\, Q_i (b_i + b_i^\dagger)
      + \tfrac{3}{4}
    \Bigr] \\
    & - t \sum_{e = (i, j),\thinspace \sigma} w_e \Bigl(
        \ee^{\ii A_e / 2} c_{j\sigma}^\dagger c_{i\sigma}
        + \ee^{-\ii A_e / 2} c_{i\sigma}^\dagger c_{j\sigma}
      \Bigr),
\end{aligned}
\end{equation}
with hopping strength \(0 < t \le 10^{-50}\). The field \(A_j(x)\) is shared by all orbital pairs \((a, b)\) on the link \((x, x + e_j)\) and is measured in \emph{pair} phase units, so each single-electron hop carries phase \(\ee^{\pm\ii A_j(x)/2}\).

\subsection{Displaced oscillator basis}\label{subsec:model-osc}

For any real displacement \(r \in \R\), define polynomials \(p_j(r, n)\) recursively by \(p_0(r, n) = r^n\) and \(p_{j + 1}(r, n) = n\,p_j(r, n - 1) - r\,p_j(r, n)\) (with the first term zero at \(n = 0\)), and set
\begin{equation}\label{eq:shift}
  W(r)_{nj}
  = \frac{\ee^{-r^2/2}\,p_j(r, n)}{\sqrt{j!\,n!}},
  \qquad j, n \in \Nat.
\end{equation}
These entries realize the unitary displacement operator \(W(r) = \exp[r(b^\dagger - b)]\) in the harmonic-oscillator number basis: \(W(r)_{nj} = W(-r)_{jn}\), \(W(0)_{nj} = \delta_{nj}\), and the rows and columns form orthonormal systems in \(\ell^2(\Nat)\). For each electronic occupation \((u, v) \in \{0, 1\}^2\) with centered charge \(q = u + v - 1 \in \{-1, 0, +1\}\), the vector \(w_n = W(-rq)_{nj}\) solves the exact original-basis atomic eigenvalue equation
\begin{equation}\label{eq:atomic-eig}
  \Bigl[\bigl(u - \tfrac{1}{2}\bigr)\bigl(v - \tfrac{1}{2}\bigr) + \omega n + \tfrac{3}{4}\Bigr] w_n
  + g q \bigl(\sqrt{n + 1}\,w_{n + 1} + \sqrt{n}\,w_{n - 1}\bigr)
  = \Bigl(\omega j + \frac{u + v - 2 u v}{2}\Bigr) w_n.
\end{equation}
Conjugating~\eqref{eq:ham-orig} by \(\prod_i W_i(r Q_i)\) therefore diagonalizes the on-site Hamiltonian to
\begin{equation}\label{eq:site-ham}
  h_i = \omega\, b_i^\dagger b_i + \tfrac{1}{2}\Pi_i,
\end{equation}
which assigns energy \(0\) to the displaced oscillator vacuum with \(0\) or \(2\) electrons, energy \(1/2\) to a singly occupied ground-oscillator site, and energy \(\ge \omega\) to any excited phonon level. Each single-electron creator \(c_{i\sigma}^\dagger\) is dressed by \(W_i(r)\), while the physical, \emph{undressed} electronic pair annihilator \(d_i = c_{i\downarrow} c_{i\uparrow}\) transforms to \(c_{i\downarrow} c_{i\uparrow}\) tensored with the exact double-displacement matrix \(W_i(-2r)\):
\begin{equation}\label{eq:undress}
  \mathcal{U}(r)_{jk} = \sum_{n = 0}^\infty W(-r)_{nk}\,W(r)_{nj} = W(-2r)_{jk},
  \qquad
  \mathcal{U}(r)_{00} = \ee^{-2 r^2},
\end{equation}
where we used \(W(r)_{nj} = W(-r)_{jn}\) so that \(\mathcal{U}(r)_{jk} = \sum_n W(-r)_{jn} W(-r)_{nk}\). For any finite cutoff \(K \in \Nat\), the finite-section Hilbert space \(\mathcal{H}_K\) retains all electronic occupations on \(\Lambda \times \{0, \dots, m - 1\}\) and displaced oscillator levels \(\{0, \dots, K\}\) at each site, with finite-section Hamiltonian \(H_K(A)\) obtained by projecting \(H(A)\) in the displaced basis and electronic pair operator \(d_{i,K}\) obtained by compressing \(\mathcal{U}(r)\) \emph{after} performing the complete infinite intermediate sum~\eqref{eq:undress}.

Two successive single-electron hops on a bond connect a paired state through two intermediate singly occupied sites with oscillator numbers \((n_1, n_2) \in \Nat^2\) and excitation energy \(1 + \omega(n_1 + n_2)\). Defining the untruncated virtual pair-transfer amplitude \(C_-(\omega, r)\) and backtracking (diagonal) amplitude \(C_+(\omega, r)\) by
\begin{equation}\label{eq:virtual-amps}
\begin{aligned}
  C_\mp(\omega, r)
  &= \sum_{n_1, n_2 = 0}^\infty
     \frac{W(r)_{n_1 0}\,W(-r)_{n_2 0}\,W(\mp r)_{n_1 0}\,W(\pm r)_{n_2 0}}{1 + \omega(n_1 + n_2)} \\
  &= \int_0^\infty \ee^{-u - 2 r^2 \mp 2 r^2 \ee^{-\omega u}}\,\dd u,
\end{aligned}
\end{equation}
we set the effective pair-transfer energy scale and retardation anisotropy to
\begin{equation}\label{eq:J-Delta}
  J = C_-(\omega, r)\,t^2,
  \qquad
  \Delta = \frac{C_+(\omega, r)}{C_-(\omega, r)} > 1.
\end{equation}
Because every term with \(n_1 + n_2\) odd enters \(C_-\) with a minus sign and \(C_+\) with a plus sign, strict retardation \(\Delta > 1\) holds for every finite \(\omega > 0\) and \(r \ne 0\). Table~\ref{tab:models} lists the four certified finite-frequency crystal families, and Figure~\ref{fig:model}(a) plots the exact curves \(C_-(\omega)\) and \(\Delta(\omega)\) along \(g^2 = \omega\).

\begin{table}[t]
\centering
\caption{The four certified finite-frequency Hubbard--Holstein crystal families, all at on-site Hubbard repulsion \(U = 1\), chemical potential \(\mu = 0\), \(g^2 = \omega\), \(r = g/\omega\), \(0 < \xi \le 10^{-16}\), \(0 < t \le 10^{-50}\), and allowed periods \(L = 4k + 2\) (\(k \ge 1\)).}
\label{tab:models}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}cccccccc@{}}
\toprule
Model & Dim.\ \(n\) & \(m\) & \(\gamma\) & \((\omega, g, r)\) & \(C_-\) & \(\Delta = C_+/C_-\) & 3D \(\langle P^\dagger P\rangle\) (\(\beta J \ge 100\)) \\
\midrule
3D high-\(\omega\) & \(3\) & \(3\) & \(31/10\) & \((1024, 32, 1/32)\) & \(> 0.996\) & \(< 1.01\) & \(\ge 0.0038\) \\
2D high-\(\omega\) & \(2\) & \(4\) & \(4\) & \((1024, 32, 1/32)\) & \(> 0.996\) & \(< 1.01\) & \(T = 0\) local limits \\
3D unit-\(\omega\) & \(3\) & \(32\) & \(6\) & \((1, 1, 1)\) & \(\ee^{-2}(1 - \ee^{-2})/2\) & \(\ee^2 < 8\) & \(\ge 0.00003\) \\
2D unit-\(\omega\) & \(2\) & \(32\) & \(4\) & \((1, 1, 1)\) & \(\ee^{-2}(1 - \ee^{-2})/2\) & \(\ee^2 < 8\) & \(T = 0\) local limits \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.15,0.95) rectangle (8.35,5.75);

  \draw[midgray,densely dotted,line width=0.65pt] (1.15,3.627) -- (8.35,3.627);

  \draw[hhverm!55,densely dashed,line width=0.65pt] (1.850,0.95) -- (1.850,5.230);
  \draw[hhblue!55,densely dashed,line width=0.65pt] (7.871,0.95) -- (7.871,3.627);

  \draw[hhverm,dash dot,line width=1.25pt]
    (1.850,5.230) -- (1.917,5.057) -- (1.994,4.878) -- (2.078,4.705) --
    (2.173,4.536) -- (2.285,4.366) -- (2.408,4.214) -- (2.554,4.069) --
    (2.713,3.950) -- (2.887,3.854) -- (3.096,3.775) -- (3.331,3.717) --
    (3.600,3.677) -- (3.850,3.656) -- (4.202,3.640) -- (4.646,3.632) --
    (5.248,3.628) -- (5.850,3.627) -- (6.646,3.627) -- (7.406,3.627) --
    (7.871,3.627) -- (8.350,3.627);

  \draw[hhblue,line width=1.40pt]
    (1.850,1.351) -- (1.917,1.541) -- (1.994,1.740) -- (2.078,1.937) --
    (2.173,2.134) -- (2.285,2.338) -- (2.408,2.529) -- (2.554,2.721) --
    (2.713,2.890) -- (2.887,3.039) -- (3.096,3.178) -- (3.331,3.294) --
    (3.600,3.389) -- (3.850,3.453) -- (4.202,3.514) -- (4.646,3.560) --
    (5.248,3.594) -- (5.850,3.611) -- (6.646,3.620) -- (7.406,3.624) --
    (7.871,3.625) -- (8.350,3.626);

  \fill[hhverm] (1.850,5.230) circle (2.2pt);
  \fill[hhblue] (1.850,1.351) circle (2.2pt);
  \fill[hhblue] (7.871,3.625) circle (2.2pt);
  \draw[hhverm,line width=0.9pt] (7.871,3.627) circle (3.6pt);

  \node[anchor=west,font=\scriptsize,text=hhverm] at (2.08,5.23)
    {\(\Delta(1) = \ee^2 \approx 7.39\)};
  \node[anchor=west,font=\scriptsize,text=hhblue] at (2.56,1.88)
    {\(C_-(1) = \tfrac{1}{2}\ee^{-2}(1 - \ee^{-2})\)};
  \draw[hhblue,line width=0.55pt,->] (2.52,1.80) -- (1.96,1.40);
  \node[anchor=north east,font=\scriptsize,text=hhblue,align=right] at (7.74,3.38)
    {\(\omega = 1024\) (\(m = 3, 4\))\\[-1pt]\(C_- > 0.996,\ \Delta < 1.01\)};
  \node[anchor=south west,font=\scriptsize,text=subgray] at (1.96,1.03)
    {\(\omega = 1\) (\(m = 32\))};

  \draw[hhverm,dash dot,line width=1.25pt] (5.05,5.34) -- (5.62,5.34);
  \fill[hhverm] (5.34,5.34) circle (1.7pt);
  \node[anchor=west,font=\scriptsize] at (5.70,5.34) {\(\Delta(\omega) = C_+/C_-\)};

  \draw[hhblue,line width=1.40pt] (5.05,4.86) -- (5.62,4.86);
  \fill[hhblue] (5.34,4.86) circle (1.7pt);
  \node[anchor=west,font=\scriptsize] at (5.70,4.86) {\(C_-(\omega) = J/t^2\)};

  \node[anchor=north west,inner sep=1.5pt,font=\footnotesize\bfseries] at (1.19,5.71) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.15,0.95) rectangle (8.35,5.75);

\foreach \tx/\lbl in {1.850/{10^0}, 3.850/{10^1}, 5.850/{10^2}, 7.850/{10^3}} {
  \draw[black,line width=0.6pt] (\tx,0.95) -- (\tx,1.08);
  \draw[black,line width=0.6pt] (\tx,5.75) -- (\tx,5.62);
  \node[below=2pt,font=\scriptsize] at (\tx,0.95) {\(\lbl\)};
}
\foreach \tx in {1.248, 1.406, 1.540, 1.656, 1.758, 2.452, 2.804, 3.054, 3.248, 3.406, 3.540, 3.656, 3.758, 4.452, 4.804, 5.054, 5.248, 5.406, 5.540, 5.656, 5.758, 6.452, 6.804, 7.054, 7.248, 7.406, 7.540, 7.656, 7.758} {
  \draw[black,line width=0.40pt] (\tx,0.95) -- (\tx,1.02);
  \draw[black,line width=0.40pt] (\tx,5.75) -- (\tx,5.68);
}
\node[font=\footnotesize] at (4.75,0.22) {Phonon frequency \(\omega\) (\(g^2 = \omega\))};

\foreach \ty/\lbl in {1.781/{10^{-1}}, 3.627/{10^0}, 5.473/{10^1}} {
  \draw[black,line width=0.6pt] (1.15,\ty) -- (1.28,\ty);
  \draw[black,line width=0.6pt] (8.35,\ty) -- (8.22,\ty);
  \node[left=2pt,font=\scriptsize] at (1.15,\ty) {\(\lbl\)};
}
\foreach \ty in {1.046, 1.225, 1.371, 1.495, 1.602, 1.696, 2.337, 2.662, 2.892, 3.071, 3.217, 3.341, 3.448, 3.542, 4.183, 4.508, 4.738, 4.917, 5.064, 5.187, 5.294, 5.389} {
  \draw[black,line width=0.40pt] (1.15,\ty) -- (1.22,\ty);
  \draw[black,line width=0.40pt] (8.35,\ty) -- (8.28,\ty);
}
\node[rotate=90,font=\footnotesize] at (0.14,3.35) {Virtual amplitude / ratio};

\node[anchor=north west,font=\footnotesize\bfseries] at (8.72,5.76) {(b)};

\begin{scope}[shift={(9.65,3.20)}]
  \fill[hhbluefill!65] (0.55,0.42) rectangle (2.65,1.80);
  \node[font=\scriptsize,text=hhblue] at (1.60,1.11) {\(\pi\)-flux};

  \draw[hhblue,line width=1.0pt] (0.55,0.42) -- (2.65,0.42);
  \draw[hhblue,line width=1.0pt] (0.55,1.80) -- (2.65,1.80);
  \draw[hhblue,line width=1.0pt] (0.55,0.42) -- (0.55,1.80);
  \draw[hhverm,densely dashed,line width=1.05pt] (2.65,0.42) -- (2.65,1.80);

  \node[font=\scriptsize,text=hhblue] at (1.60,0.23) {\(+\)};
  \node[font=\scriptsize,text=hhblue] at (1.60,1.98) {\(+\)};
  \node[font=\scriptsize,text=hhblue] at (0.28,1.11) {\(+\)};
  \node[font=\scriptsize,text=hhverm] at (2.92,1.11) {\(-\)};

  \foreach \cx/\cy/\col in {0.55/0.42/hhblue, 2.65/0.42/hhplum, 0.55/1.80/hhplum, 2.65/1.80/hhblue} {
    \draw[\col,fill=white,line width=0.8pt]
      (\cx,\cy+0.21) -- (\cx-0.19,\cy-0.13) -- (\cx+0.19,\cy-0.13) -- cycle;
    \fill[\col] (\cx,\cy+0.21) circle (1.3pt);
    \fill[\col] (\cx-0.19,\cy-0.13) circle (1.3pt);
    \fill[\col] (\cx+0.19,\cy-0.13) circle (1.3pt);
  }
  \node[anchor=south,font=\scriptsize\bfseries,text=subgray] at (1.60,2.14)
    {Cells (\(p_x = \pm 1\)), \(\pi\)-flux};
\end{scope}

\begin{scope}[shift={(9.60,1.08)}]
  \draw[subgray!65,line width=0.75pt]
    (0.35,1.25) -- (1.65,1.25) -- (2.95,1.25)
    (0.35,0.35) -- (1.65,0.35) -- (2.95,0.35);
  \draw[hhblue,line width=1.2pt] (0.35,0.35) -- (0.35,1.25);
  \draw[hhblue,line width=1.2pt] (2.95,0.35) -- (2.95,1.25);
  \draw[hhverm,densely dashed,line width=0.9pt] (-0.05,0.80) -- (3.35,0.80);

  \foreach \lx/\lt/\lb in {0.35/{o}/{o-1}, 1.65/{o+1}/{o-2}, 2.95/{o+2}/{o-3}} {
    \fill[hhblue] (\lx,1.25) circle (2.2pt);
    \draw[hhblue,fill=white,line width=0.9pt] (\lx,0.35) circle (2.2pt);
    \node[above=2pt,font=\scriptsize,text=subgray] at (\lx,1.25) {\(\lt\)};
    \node[below=2pt,font=\scriptsize,text=subgray] at (\lx,0.35) {\(\lb\)};
  }
  \node[anchor=west,font=\scriptsize,text=hhverm] at (3.38,0.80) {cuts};
  \node[anchor=north,font=\scriptsize\bfseries,text=subgray] at (1.65,-0.16)
    {Reflected halves (\(L = 4k + 2\))};
\end{scope}
\end{tikzpicture}
\caption{Virtual pair-transfer parameters and reflection-positive lattice geometry. (a) Exact untruncated virtual pair-transfer amplitude \(C_-(\omega)\) (solid blue) and diagonal-to-pair anisotropy \(\Delta(\omega) = C_+(\omega)/C_-(\omega)\) (dash-dotted vermilion) along \(g^2 = \omega\) on a logarithmic scale. At \(\omega = 1024\) (\(r = 1/32\)), \(C_- > 0.996\) (solid blue circle) and \(\Delta < 1.01\) (open vermilion ring), whereas at unit frequency \(\omega = g = 1\) (\(r = 1\)), \(C_- = \frac{1}{2}\ee^{-2}(1 - \ee^{-2}) \approx 0.0585\) and \(\Delta = \ee^2 \approx 7.39\). (b) Top: elementary intercell square of triangular three-site cells (\(m = 3\)), with alternating intracell signs \(p_x = \pm 1\) and \(\pi\)-flux intercell signs \(s_j(x)\) (solid \(+\), dashed \(-\)). Bottom: antipodal reflection cuts on a periodic ring of length \(L = 4k + 2\) (shown for \(L = 6\)), pairing layer \(o + l\) with \(o - 1 - l\) so both crossing seams carry the same positive channel matrix \(t(\mathbf{1}\mathbf{1}^\top + \xi I)/\sqrt{m}\).}
\label{fig:model}
\end{figure}

\subsection{Infinite-phonon-number limit}\label{subsec:model-cutoff}

At fixed box \(\Lambda\), inverse temperature \(\beta > 0\), Peierls field \(A\), and real time \(s \in \R\), we remove the oscillator truncation \(K \to \infty\) before any thermodynamic or zero-temperature limit. Let \(\Omega = \mathcal{P}(\Lambda \times \{0, \dots, m - 1\} \times \{\uparrow, \downarrow\}) \times \Nat^{\Lambda \times \{0, \dots, m - 1\}}\) be the countable displaced electron--phonon Fock basis, let \(\mathcal{K} = \ell^2(\Omega \times \Omega; \R)\) denote the real Hilbert space of Hilbert--Schmidt kernels on \(\Omega\), and let \(\widetilde{\mathcal{K}} = \ell^2((\Omega \times \{0, 1\})^2; \R)\) denote its real doubled counterpart used for complex Peierls Hamiltonians. Extending each finite-section matrix \(M_K\) by zero outside \(\mathcal{H}_K\) defines a kernel \(\iota_K(M_K) \in \mathcal{K}\) (and analogously on \(\widetilde{\mathcal{K}}\) for real doubled matrices).

For any real Peierls field \(A\), write \(Z_K(\beta, A) = \re \Tr \exp(-\beta H_K(A))\) and define the cutoff-removed partition function, total free energy, and zero-field electronic pair correlation by
\begin{equation}\label{eq:cutoff-limits}
\begin{aligned}
  Z(\beta, A) &= \lim_{K \to \infty} Z_K(\beta, A),
  \qquad
  F(\beta, A) = -\frac{1}{\beta}\log Z(\beta, A), \\
  \langle d_{0a}^\dagger d_{zb} \rangle_{\beta, L}
  &= \lim_{K \to \infty} \frac{\Tr\bigl(\ee^{-\beta H_K(0)} d_{(0,a),K}^\dagger d_{(z \bmod L, b),K}\bigr)}{\Tr(\ee^{-\beta H_K(0)})}.
\end{aligned}
\end{equation}
Similarly, letting \(P_K = (m V)^{-1} \sum_{x, a} d_{(x, a), K}\) be the uniform electronic pair operator, the zero-field finite-cutoff pair condensate density is \(\rho_{L, K} = \langle P_K^\dagger P_K \rangle_{\beta, L, K}\). For each intercell link \((x, x + e_j)\), differentiating the Peierls-weighted bond hopping \(-\ee^{\ii s/2} M_{j,x} - \ee^{-\ii s/2} M_{j,x}^\top\) at \(s = 0\) defines the Hermitian link current \(J_{j,x,K} = \frac{\ii}{2}(M_{j,x}^\top - M_{j,x})\) (with real skew-symmetric part \(X_{j,x,K} = \frac{1}{2}(M_{j,x}^\top - M_{j,x}) = -\ii J_{j,x,K}\)) and diamagnetic link stress \(T_{j,x,K} = \frac{1}{4}(M_{j,x} + M_{j,x}^\top)\). With zero-field real-time Heisenberg evolution \(B(s) = \ee^{\ii s H_K(0)} B \ee^{-\ii s H_K(0)}\), the finite-cutoff local stress and real-time current commutator are
\begin{equation}\label{eq:rt-def}
  \mathcal{T}_{j, K} = \langle T_{j, 0, K} \rangle_{\beta, L, K},
  \qquad
  \mathcal{L}_{ij, K}(z, s) = \im\,\frac{\Tr\bigl(\ee^{-\beta H_K(0)} [J_{j, 0, K}, J_{i, z \bmod L, K}(s)]\bigr)}{\Tr(\ee^{-\beta H_K(0)})},
\end{equation}
whose \(K \to \infty\) limits are denoted \(\mathcal{T}_j(\beta, L)\) and \(\mathcal{L}_{ij}(\beta, L; z, s)\). Theorem~\ref{thm:setup} proves that every limit in~\eqref{eq:cutoff-limits}--\eqref{eq:rt-def} exists unconditionally and that all zero-field thermal and dynamical observables agree with inner products against a single thermal kernel \(G_\beta \in \mathcal{K}\) on the full Fock space evolved by a strongly continuous unitary group \(C(s) + \ii S(s)\).

\subsection{Main theorems}\label{subsec:model-theorems}

All four results below hold simultaneously across the four parameter rows of Table~\ref{tab:models}, for every fixed choice of \(0 < \xi \le 10^{-16}\) and \(0 < t \le 10^{-50}\) independent of volume, temperature, and phonon rank.

\begin{theorem}[Microscopic structure and Fock-space dynamics]\label{thm:setup}
For every row \((n, m, \gamma, \omega, g, r)\) of Table~\ref{tab:models}, every \(0 < \xi \le 10^{-16}\), \(0 < t \le 10^{-50}\), and every even \(d \ge 2\) (\(L = 2(d + 1)\)):
\begin{enumerate}
  \item \emph{Oscillators and CAR.} The displaced matrix elements~\eqref{eq:shift} satisfy the exact original-basis atomic eigenvalue equation~\eqref{eq:atomic-eig}, row and column orthonormality, \(\mathcal{U}(r)_{00} = \ee^{-2 r^2}\), and the exact integral identity~\eqref{eq:virtual-amps}, yielding \(C_- > 0.996\), \(1 < \Delta < 1.01\) at \((\omega, g) = (1024, 32)\) and \(C_- = \frac{1}{2}\ee^{-2}(1 - \ee^{-2})\), \(C_+ = \frac{1}{2}(1 - \ee^{-2})\), \(\Delta = \ee^2 < 8\) at \((\omega, g) = (1, 1)\). The occupation matrices satisfy the exact CAR.
  \item \emph{Reflection geometry.} The hopping graph is simple, obeys \(\pi\)-flux~\eqref{eq:piflux} around every intercell plaquette, has strictly positive-definite seam channel matrix \(t(1 + \xi\delta_{ab})/\sqrt{m}\), and obeys exact reflection sign identities across both antipodal cuts normal to every axis \(i\) and origin \(o\).
  \item \emph{Gibbs semigroups on the full Fock space and zero-field half filling.} At zero field (\(A = 0\)), the zero-extended heat kernels \(\iota_K(\ee^{-\beta H_K(0)})\) converge in \(\mathcal{K}\) to an unconditional semigroup \(U(\beta)\) satisfying \(Z(\beta, 0) = \sum_{i \in \Omega} U(\beta)_{ii} = \norm{U(\beta/2)}_{\mathcal{K}}^2 > 0\) whose right derivative at \(0\) recovers \(-H_K(0)\) on every finite section. For every real Peierls field \(A\), the real doubled heat kernels converge in \(\widetilde{\mathcal{K}}\) to an unconditional semigroup \(\widetilde{U}_A(\beta)\) recovering the doubled generator \(-\widetilde{H}_K(A)\) and obeying \(2 Z(\beta, A) = \sum_{i} \widetilde{U}_A(\beta)_{ii} = \norm{\widetilde{U}_A(\beta/2)}_{\widetilde{\mathcal{K}}}^2 > 0\), with \(Z(\beta, A) = \lim_{K \to \infty} Z_K(\beta, A) > 0\) and \(s \mapsto F(\beta, s A)\) in \(C^\infty(\R)\). At zero field (\(A = 0\)) and every \(\beta > 0\), the mean total charge vanishes identically (\(\lim_{K\to\infty} \langle Q_{\mathrm{tot}} \rangle_{\beta, L, K} = 0\)) and every electronic pair correlation~\eqref{eq:cutoff-limits} converges.
  \item \emph{Real-time unitary dynamics and gauge holonomy.} The first and second Peierls derivatives at \(s = 0\) equal \(J_{j,x,K}\) and \(T_{j,x,K}\). At zero external field (\(A = 0\)), there exist a strongly continuous unitary group \(C(s) + \ii S(s)\) on \(\mathcal{K} \oplus \ii\mathcal{K}\) whose strong derivative at \(0\) on each finite-section kernel \(u = \iota_K(M)\) equals \(\ii\lim_{\ell \to \infty} \iota_\ell(H_\ell(0) u)\), together with strong operator limits \(Q, P, D_x, X_{j,x}, Y_{j,x}\) of the total charge, uniform pair operator, local pair operator, skew current \(X_{j,x,K}\), and stress, such that at every \(\beta > 0\) the half-temperature kernel \(G = U(\beta/2)\) realizes exact half filling \(\langle G, Q G \rangle/Z = 0\), uniform pair condensate density \(\norm{P G}^2/Z\), pair correlations \(\langle D_{0a} G, D_{zb} G \rangle/Z\), stresses \(\langle G, Y_{j,0} G \rangle/Z\), and real-time current commutators as \(K \to \infty\). Moreover, for every \(\beta > 0\), axis \(j\), and \(s \in \R\), the uniform field \(s\) on \(j\)-links obeys \(Z(\beta, s e_j) = Z(\beta, L s A_j^{\mathrm{seam}})\).
\end{enumerate}
\end{theorem}

\begin{theorem}[Positive-temperature superconductivity in three dimensions]\label{thm:warm}
Let \((m, \omega, r, \gamma, \rho_{\min})\) be either \((3, 1024, 1/32, 31/10, 0.0038)\) or \((32, 1, 1, 6, 0.00003)\) in dimension \(n = 3\), and fix \(0 < \xi \le 10^{-16}\) and \(0 < t \le 10^{-50}\). For every fixed \(\beta\) with \(\beta J \ge 100\) (necessarily \(\beta > 0\)) and every even \(d \ge 2\) (\(L = 2(d + 1)\)):
\begin{enumerate}
  \item The cutoff-removed electronic pair condensate density exists and satisfies
  \begin{equation}\label{eq:warm-odlro}
    \rho_L(\beta) = \lim_{K \to \infty} \langle P_K^\dagger P_K \rangle_{\beta, L, K} \ge \rho_{\min}.
  \end{equation}
  \item Whenever \(\beta \le L\), let \(A_a^{\mathrm{seam}}\) place unit pair phase on the single periodic seam \(x_a = -1\) normal to axis \(a \in \{1, 2, 3\}\), and for any real profile \(f \colon \Lambda \to \R\) invariant under shifts along axis \(a\) (\(f(x + e_a) = f(x)\)), let \(A_a^f\) place phase \(f(x)\) on every forward \(a\)-link at \(x\) and zero elsewhere. Then
  \begin{equation}\label{eq:warm-stiff}
    \Upsilon_L(\beta)
    = \frac{1}{L} \left.\frac{\dd^2}{\dd s^2} F(\beta, s A_a^{\mathrm{seam}})\right\vert_{s = 0}
    \ge 10^{-34} m J,
    \qquad
    \left.\frac{\dd^2}{\dd s^2} F(\beta, s A_a^f)\right\vert_{s = 0}
    \ge \Upsilon_L(\beta) \sum_{x \in \Lambda} f(x)^2.
  \end{equation}
\end{enumerate}
\end{theorem}

To state the zero-temperature results in both two and three dimensions without selecting a cooling schedule, call a filter \(\mathcal{F}\) on an index set \(\mathcal{X}\) together with maps \(D \colon \mathcal{X} \to \Nat\) and \(\beta \colon \mathcal{X} \to \R\) a \emph{proper joint limit} if \(\mathcal{F}\) is nontrivial, \(D \to \infty\) and \(\beta \to \infty\) along \(\mathcal{F}\), and \(D\) is eventually even along \(\mathcal{F}\) (an explicit witness is the cofinite tail filter \(i \to \infty\) on \(\Nat\) with \(D(i) = 2(i + 1)\) and \(\beta(i) = i + 1\)). For a limiting stress tuple \(T = (T_j)\) and limiting real-time current commutator \(L_{jk}(z, s)\) on \(\Z^n \times \R\), define for distinct axes \(i \ne j\), transverse wave number \(p \in \R\), and imaginary frequency \(\ii\eta\) (\(\eta > 0\)) the imaginary-frequency transverse response kernel~\cite{kubo1957,swz1993} and its static limit:
\begin{equation}\label{eq:K-static}
  K_j(p e_i, \ii\eta)
  = T_j - \int_0^\infty \ee^{-\eta s} \sum_{z \in \Z^n} \cos(p z_i)\, L_{jj}(z, s)\,\dd s,
  \qquad
  K_j^{\mathrm{st}}(p) = \inf_{\eta > 0} K_j(p e_i, \ii\eta).
\end{equation}

\begin{theorem}[Zero-temperature superconducting phase in 2D and 3D]\label{thm:cold}
For every row \((n, m, \gamma, \omega, g, r)\) of Table~\ref{tab:models}, every \(0 < \xi \le 10^{-16}\), \(0 < t \le 10^{-50}\), and every proper joint limit \((\mathcal{F}, D, \beta)\):
\begin{enumerate}
  \item \emph{Existence of joint local limits.} There exists a finer proper joint limit \(\mathcal{G} \le \mathcal{F}\) along which all off-site electronic pair correlations \(\langle d_{0a}^\dagger d_{zb} \rangle_{\beta, 2(D+1)}\) (\(z \in \Z^n \setminus \{0\}\)), local stresses \(\mathcal{T}_j(\beta, 2(D+1))\), and real-time current commutators \(\mathcal{L}_{jk}(\beta, 2(D+1); z, s)\) converge pointwise to limits \(C_{ab}(z)\), \(T_j\), and \(L_{jk}(z, s)\).
  \item \emph{Pointwise superconducting ODLRO.} For \emph{every} orbital pair \((a, b)\) and \emph{every} function \(u \colon \Z^n \to \R\) obtained as the pointwise limit of \(\langle d_{0a}^\dagger d_{zb} \rangle_{\beta, 2(D+1)}\) along \(\mathcal{F}\) for all \(z \ne 0\), the cofinite limit as \(z\) escapes every finite subset of \(\Z^n\) exists and obeys
  \begin{equation}\label{eq:cold-odlro}
    \lim_{z \to \infty} u(z) = c \ge 0.006\,\ee^{-4 r^2}.
  \end{equation}
  \item \emph{Static transverse stiffness and optical limit.} For \emph{every} stress and current limit \((T, L)\) along \(\mathcal{F}\) and every distinct pair of axes \(i \ne j\): the spatial sum in~\eqref{eq:K-static} is absolutely summable for all \(p, s \in \R\); for every \(p \in \R\) and \(\eta > 0\), \(\ee^{-\eta s}\cos(p z_i) L_{jj}(z, s)\) is integrable on \((0, \infty)\) with \(\sum_{z \in \Z^n} \int_0^\infty \ee^{-\eta s}\abs{\cos(p z_i) L_{jj}(z, s)}\,\dd s < \infty\); the kernel obeys
  \begin{equation}\label{eq:cold-floor}
    10^{-8} m J \le K_j(0, \ii\eta) \le K_j(p e_i, \ii\eta) \qquad (\forall p \in \R,\ \eta > 0);
  \end{equation}
  the static limit \(\lim_{\eta \downarrow 0} K_j(p e_i, \ii\eta) = K_j^{\mathrm{st}}(p) \ge 10^{-8} m J\) exists for every \(p \in \R\); and the static transverse limit coincides with the optical limit:
  \begin{equation}\label{eq:cold-equal}
    \lim_{p \to 0} \lim_{\eta \downarrow 0} K_j(p e_i, \ii\eta)
    = K_j^{\mathrm{st}}(0)
    = \lim_{\eta \downarrow 0} K_j(0, \ii\eta)
    \ge 10^{-8} m J.
  \end{equation}
\end{enumerate}
\end{theorem}

Finally, to formulate spectral gaps cleanly on the untruncated Fock space of any finite box, write \(S_K^{\pm} = \sum_i c_{i,\uparrow/\downarrow}^\dagger c_{i,\downarrow/\uparrow}\) for the total electronic spin-raising and lowering operators on \(\mathcal{H}_K\), and call a real vector \(v \in \mathcal{H}_K\) a \emph{spin singlet} if \(S_K^+ v = S_K^- v = 0\). For any predicate \(\mathcal{P}_K\) on finite-section real vectors, let \(\mathcal{E}(\mathcal{P})\) denote the set of limiting Rayleigh quotients \(\lim_{\ell \to \infty} (\langle u_\ell, H_{k_\ell}(0) u_\ell \rangle + \langle v_\ell, H_{k_\ell}(0) v_\ell \rangle)\) over arbitrary sequences of complex finite-support trial states \(u_\ell + \ii v_\ell \in \mathcal{H}_{k_\ell} \oplus \ii\mathcal{H}_{k_\ell}\) with \(u_\ell, v_\ell \in \mathcal{P}_{k_\ell}\) and \(\norm{u_\ell}^2 + \norm{v_\ell}^2 \to 1\).

\begin{theorem}[Uniform excitation gaps]\label{thm:gaps}
For every row of Table~\ref{tab:models}, every \(0 < \xi \le 10^{-16}\), \(0 < t \le 10^{-50}\), and every even \(d \ge 2\) (\(L = 2(d + 1)\)), let
\begin{equation}\label{eq:row-sum}
  T = \max_{i} \sum_{e \ni i} \abs{t w_e},
  \qquad
  \sigma = \frac{1}{2} - 16 T.
\end{equation}
Then \(0 \le T \le 1024 t\) and \(\sigma \ge 0.49\), and there exists a grand-canonical ground-state energy \(y \in \R\) equal to \(\inf \mathcal{E}(\text{all}) = \inf \mathcal{E}(N_\uparrow - N_\downarrow = 0)\) such that:
\begin{enumerate}
  \item \emph{Singlet ground state in the full Fock space.} There exists a normalized real vector \(\psi \in \ell^2(\Omega)\) with \(\sum_{x \in \Omega} \psi(x)^2 = 1\) whose restriction \(\psi_K\) to every finite section \(\mathcal{H}_K\) is a spin singlet and whose Galerkin residual vanishes: \(\lim_{K \to \infty} \norm{H_K(0)\psi_K - y\,\psi_K}_2^2 = 0\).
  \item \emph{Uniform sector gaps.} Uniformly in the box size \(L\) and phonon rank \(K\), every limiting energy \(e\) in the indicated sector obeys the lower bound (equivalently, \(\inf \mathcal{E}(\cdot)\) obeys the bound with \(\inf\varnothing = +\infty\) for empty sectors \(q\)):
  \begin{align}
    e &\ge y + \sigma \abs{q} && \bigl(\forall q \in \R,\ e \in \mathcal{E}(N_\uparrow - N_\downarrow = q)\bigr), \label{eq:gap-q}\\
    e &\ge y + \sigma && \bigl(\forall e \in \mathcal{E}(N\text{ odd})\bigr), \label{eq:gap-odd}\\
    e &\ge y + 2\sigma && \bigl(\forall e \in \mathcal{E}(N\text{ even},\ \perp \text{singlets})\bigr). \label{eq:gap-spin}
  \end{align}
\end{enumerate}
\end{theorem}

The remainder of the paper presents the proof of Theorems~\ref{thm:setup}--\ref{thm:gaps}: Section~\ref{sec:condensate} establishes the two-time infrared bound, effective link exchange, and 3D condensation; Section~\ref{sec:stiffness} constructs the infinite-phonon-number limit and proves positive-temperature stiffness; Section~\ref{sec:zerotemp} derives 2D and 3D zero-temperature pointwise ODLRO and the Ward-identity equality of static transverse and optical stiffnesses; Section~\ref{sec:gaps} proves the uniform single-electron and spin gaps; and Section~\ref{sec:discussion} discusses physical implications and open problems.

%% file: condensate.tex
\section{Three-Dimensional Pair Condensation}\label{sec:condensate}

This section establishes the finite-cutoff electronic pair condensate lower bounds in Theorem~\ref{thm:warm}(1). All estimates below hold at every finite oscillator rank \(K\) exceeding a single threshold independent of the torus period \(L\) and inverse temperature \(\beta\).

\subsection{Particle--hole glide symmetry}\label{subsec:cond-glide}

Although each unit cell contains triangles whenever \(m \ge 3\) (so the hopping graph is not bipartite), the zero-field Hamiltonian \(H_K(0)\) possesses an exact particle--hole glide symmetry at every cutoff \(K\). Fix a coordinate axis \(j \in \{1, \dots, n\}\), translate every cell by one step \(x \mapsto x + e_j\), apply a particle--hole transformation on every electronic mode with the real phase sign \(\chi_j(x) = (-1)^{\sum_{i \le j} x_i}\), and reverse the sign of every local oscillator coordinate (\(W(r) \mapsto W(-r)\)). Under translation \(x \mapsto x + e_j\), the staggered intracell sign \(p_x\) reverses, canceling the sign change of particle--hole conjugation on intracell bonds. On intercell bonds in direction \(k\), the extra minus sign from particle--hole exchange combines with \(\chi_j\) to satisfy \(-\chi_j(x + e_k)\chi_j(x) s_k(x) = s_k(x + e_j)\). Because this signed permutation of the finite-section basis commutes with \(H_K(0)\) and negates the total charge \(Q_{\mathrm{tot}} = \sum_i Q_i\), the grand-canonical expectation \(\langle Q_{\mathrm{tot}} \rangle_{\beta, L, K} = 0\) vanishes identically at every \(\beta > 0\) and every \(K \in \Nat\).

\subsection{Two-time infrared bound}\label{subsec:cond-ir}

Cut the torus \(\Lambda\) normal to a coordinate axis \(j\) between layers \(o - 1\) and \(o\) and at the antipodal cut between \(o + d\) and \(o + d + 1\) (Figure~\ref{fig:model}(b)), pairing layer \(o + l\) in the left half with layer \(o - 1 - l\) in the right half for \(0 \le l \le d\). With the compensating reflection sign \(\rho_x = (-1)^l s_j(x)\), combining particle--hole conjugation on the right half~\cite{macris1996} with oscillator parity reversal preserves the signs of all interior bonds (both intracell and intercell) and matches the two crossing seams because \(L/2 = d + 1\) is odd:
\begin{equation}\label{eq:seam-channel}
  M_{\mathrm{cut}}(a, b) = \frac{t}{\sqrt{m}}\bigl(1 + \xi\delta_{ab}\bigr).
\end{equation}
Crucially, \(M_{\mathrm{cut}}\) decomposes into the rank-one symmetric orbital-sum channel \(t\,\mathbf{1}\mathbf{1}^\top / \sqrt{m}\) plus \(m\) positive individual-orbital channels \(t\xi I / \sqrt{m}\); retaining all \(m + 1\) channels yields reflection positivity both for orbital-sum probes and (in Section~\ref{sec:zerotemp}) for orbital-difference probes.

Because the Hamiltonian contains only single-electron hopping, reflection positivity acts directly on \emph{two-time} pair insertions defined through time-ordered heat products along an ordered list \(\ell\) of distinct time bins of width \(\delta > 0\) covering all active labels and satisfying \(\abs{\ell}\delta \le \beta\). For a single bin, an insertion of \(A\) represents the bin average \(\int_0^1 \ee^{-(1-v)\delta H_K} A \ee^{-v\delta H_K}\,\dd v\), and for multiple odd fermionic labels we extract the coefficient of the ordered exterior monomial, keeping all fermionic exchange signs even when labels share a bin. Let \(a_{x\sigma}^+ = \sum_{a = 0}^{m - 1} c_{(x, a), \sigma}^\dagger W_{(x,a)}(r)\) denote the unnormalized orbital-sum creator at cell \(x\) and \(a_{x\sigma}^- = (a_{x\sigma}^+)^\top\). Given a real cell profile \(f \colon \Lambda \to \R\) and a time-bin weight \(w_{\alpha\alpha'}\) supported on \(\ell \times \ell\), form the two-time pair source
\begin{equation}\label{eq:two-time-source}
  \mathcal{B}_w(f)
  = \sum_{x, \alpha, \alpha', p = \pm 1}
    f_x\,w_{\alpha\alpha'}\,p\, a_{x\uparrow}^p(\alpha)\, a_{x\downarrow}^p(\alpha'),
\end{equation}
and let \(Q_w(f)\) denote the normalized four-label time-ordered thermal expectation of two copies of \(\mathcal{B}_w(f)\).

\begin{proposition}[Two-time fermionic infrared bound]\label{prop:two-time-ir}
For every finite cutoff \(K \in \Nat\), every even \(d \ge 2\), every \(t > 0\), \(\xi \ge 0\), every ordered list \(\ell\) of distinct bins of width \(\delta > 0\) with \(\abs{\ell}\delta \le \beta\) covering all active labels, and every real cell potential \(v \colon \Lambda \to \R\), letting \(\mathcal{L}\) be the positive nearest-neighbor cell Laplacian on \(\Lambda\),
\begin{equation}\label{eq:two-time-ir}
  Q_w(\mathcal{L} v)
  \le \frac{2 m}{\delta^2 t^2} \Bigl(\sum_{\alpha, \alpha'} w_{\alpha\alpha'}^2\Bigr)
      \sum_{x \in \Lambda} \sum_{j = 1}^{n} \bigl(v_x - v_{x + e_j}\bigr)^2.
\end{equation}
In particular, taking \(N \ge 1\) disjoint windows of length \(s = 65536\) with \(N s \le \beta\), relative-time kernel \(M(u) = \exp[-u/2 - r^2(1 + \ee^{-\omega u})]\), a uniform mesh of \(P\) bins per window with \(0 < \delta \le 10^{-30}\) and \(P \delta = s\) satisfying \(\delta^2 B \ge s / 12\) and \(s C_- \le 0.502\,\delta^2 B\) (where \(B = \sum_{i \ne j} M(\abs{i - j}\delta)^2\)), and weights \(w_{ij} = M(\abs{i - j}\delta)/(2 m N B)\) off the bin diagonal within each window, one has
\begin{equation}\label{eq:sampled-ir}
  Q_w(\mathcal{L} v)
  \le \frac{0.251}{m J N s} \sum_{x \in \Lambda} \sum_{j = 1}^{n} \bigl(v_x - v_{x + e_j}\bigr)^2.
\end{equation}
\end{proposition}

\begin{proof}[Sketch of proof]
Separating the torus across any cut normal to axis \(j\), let \(X_i, Y_i\) be the linear boundary-transmission modes carrying the two spin species with mixed anticommutators \(\{X_i, X_j^\top\} = b\,\mathbf{1}_{\alpha_i = \alpha_j} I\) and \(\{Y_i, Y_j^\top\} = b\,\mathbf{1}_{\alpha'_i = \alpha'_j} I\), where \(b = \sqrt{m}/(\delta t)\) is set by the symmetric channel \(t/\sqrt{m}\) in~\eqref{eq:seam-channel}. For the boundary pair operator \(L = \sum_i w_i X_i Y_i\) over distinct ordered label pairs \((\alpha_i, \alpha'_i)\), the CAR yield the exact identity
\begin{equation}\label{eq:car-face}
  L L^\top - L^\top L
  = b^2 \sum_i w_i^2 I
    - b \sum_{i, j} w_i w_j \Bigl(
        \mathbf{1}_{\alpha'_i = \alpha'_j} X_j^\top X_i
        + \mathbf{1}_{\alpha_i = \alpha_j} Y_j^\top Y_i
      \Bigr).
\end{equation}
Grouping terms sharing a common bin label shows that both subtracted sums are positive semidefinite. Summing the two charge signs \(p = \pm 1\) gives boundary factor \(2 b^2 \sum w^2 = 2 m (\delta t)^{-2} \sum w^2\). Comparing \(\mathcal{L} v\) against the left- and right-duplicated potentials \(v^\ell, v^r\) and applying the finite reflection maximum principle over all cuts~\cite{dls1978,fils1978} proves~\eqref{eq:two-time-ir}. For the sampled kernel \(M\), using \(r^2\omega = 1\) gives \(\abs{M(u) - M(v)} \le 2\abs{u - v}\) and \(\int_0^\infty M(u)^2\,\dd u = C_-\), ensuring existence of a mesh \((P, \delta)\) obeying \(\delta^2 B \ge s / 12\) and \(s C_- \le 0.502\,\delta^2 B\); substituting \(\sum w^2 = (4 m^2 N B)^{-1}\) into~\eqref{eq:two-time-ir} gives~\eqref{eq:sampled-ir}.
\end{proof}

\paragraph{Relation to earlier two-time bounds.}
Cao's Master Theorem~A~\cite[Sec.~IV.E and Appendix~C]{cao2026} (see also local compression in~\cite[Appendix~D]{cao2026}) likewise establishes a reflection-positivity infrared bound for imaginary-time-separated pair sources on \(L = 4k + 2\) periodic \(\pi\)-flux multi-orbital lattices in finite-dimensional repulsive Hubbard bilayers, rotating time-tagged exterior modes and deleting collisions among distinguished hopping insertions. Here Proposition~\ref{prop:two-time-ir} works directly from the CAR boundary-commutator identity~\eqref{eq:car-face} at every finite oscillator cutoff \(K\) (retaining fermionic exchange signs for labels sharing a time bin); Section~\ref{subsec:cond-equal} then reduces two-time sources to equal-time displaced pairs via the cutoff-uniform matrix-unit projections~\eqref{eq:matrix-unit-id} without incurring factors growing with \(K\), and Section~\ref{subsec:cond-cubic} restores the physical electronic pair through the exact vacuum matrix element \(\mathcal{U}(r)_{00} = \ee^{-2 r^2}\).

\subsection{Reduction to equal time}\label{subsec:cond-equal}

To pass from the two-time form \(Q_w(f)\) to an equal-time observable without introducing factors growing with phonon rank \(K\), we first control the excitation probability at each fixed site. Let \(P_i\) project onto the local displaced oscillator vacuum with \(0\) or \(2\) electrons, so \(h_i \ge (1 - P_i)/2\) by~\eqref{eq:site-ham}.

\begin{lemma}[Cutoff-uniform local excitation bound]\label{lem:local-cold}
Suppose \(\omega \ge 1\), \(\beta \ge 1024\), \(0 \le t \le 10^{-50}\), and \(\beta t^2 \ge 1\). At every finite cutoff \(K \in \Nat\) and every site \(i\), the zero-field Gibbs state satisfies
\begin{equation}\label{eq:local-cold}
  \langle h_i \rangle \le 10^{10} t^2,
  \qquad
  q_i = \langle 1 - P_i \rangle \le (2 \times 10^5 t)^2,
\end{equation}
and for every normalized trial state \(\nu\) on \(\mathcal{H}_K\),
\begin{equation}\label{eq:entropy-free}
  \beta \langle H_K(0) \rangle \le \beta\,\nu(H_K(0)) + 1.001\,m V.
\end{equation}
\end{lemma}

\begin{proof}[Sketch of proof]
Detach all hopping edges incident on site \(i\) by writing \(H_K(0) = R_i + h_i + B_i\), where \(R_i\) commutes with every local matrix unit at \(i\) and \(\norm{B_i} \le 4096 t\) (degree at most \(2(n + 1)m \le 256\), each edge of norm at most \(16 t\)). By local charge conservation \(\langle B_i \rangle_{R_i + h_i} = 0\), the Bogoliubov tangent inequality gives \(Z(R_i + h_i) \le Z(H_K(0))\). Comparing \(R_i + h_i / 2\) with \(R_i + h_i\) factors out the local oscillator traces \((2 + 2\ee^{-u/2})\sum_{k = 0}^K \ee^{-u\omega k} \in [2, 2 + 8\times 10^{-60}]\) at \(u = \beta/2, \beta\), so \(Z(R_i + h_i/2) \le \ee\,Z(H_K(0))\). Applying the tangent inequality in the reverse direction yields \(\beta\langle B_i + h_i/2 \rangle \le 1\). Since \(P_i B_i P_i = 0\), Cauchy--Schwarz gives \(\abs{\langle B_i \rangle} \le 8192 t \sqrt{q_i}\), and combining with \(q_i/2 \le \langle h_i \rangle\) and \(\beta t^2 \ge 1\) yields~\eqref{eq:local-cold}. Comparing \(-\beta H_K(0)\) against \(-512 H_0\) (with \(\log\Tr\ee^{-512 H_0} \le m V\) and \(512\langle H_0 \rangle \le 0.001 m V\)) gives~\eqref{eq:entropy-free} with no \(\log(K + 1)\) entropy penalty.
\end{proof}

Now define the real equal-time pair operator \(\tau_i^+ = c_{i\uparrow}^\dagger c_{i\downarrow}^\dagger \otimes I_{\mathrm{osc}}\) (acting as the identity on all displaced oscillator levels), \(\tau_i^- = (\tau_i^+)^\top\), and
\begin{equation}\label{eq:Ax-def}
  A_x = \frac{1}{2 m} \sum_{a = 0}^{m - 1} \bigl(\tau_{xa}^+ + \tau_{xa}^-\bigr).
\end{equation}
For any real symmetric operators \(A'_x\) satisfying \(\norm{A'_x - A_x} \le 10^{-14}\), define the \(N\)-window thermal average
\begin{equation}\label{eq:CN-def}
  C_N(B, D)
  = \frac{1}{N^2} \sum_{i, j = 0}^{N - 1}
    \frac{\Tr\bigl(\ee^{-(\beta - s\abs{i - j}) H_K} B\,\ee^{-s\abs{i - j} H_K} D\bigr)}{\Tr(\ee^{-\beta H_K})}.
\end{equation}
With the sampled mesh \((P, \delta)\) of Proposition~\ref{prop:two-time-ir}, for \(0 < t \le 10^{-50}\), \(N \ge 10^{95}\), \(N s \le \beta\), and all sufficiently large \(K\) (uniformly in \(L\) and \(\beta\)), we prove
\begin{equation}\label{eq:two-to-one}
  \Bigl\lvert Q_w(f) - C_N\Bigl(\sum_x f_x A'_x, \sum_x f_x A'_x\Bigr) \Bigr\rvert
  \le 10^{-12} \Bigl(\sum_x \abs{f_x}\Bigr)^2.
\end{equation}
To obtain~\eqref{eq:two-to-one} uniformly in \(K\), discard at most five adjacent partner windows per window on the \(N\)-cycle (contributing \(O(N^{-1})\) by a universal \(\ee^{4m}\) trace bound on four-operator thermal traces). On every retained window pair, reserve a buffer of width \(a = s/2 = 32768\) on each side of the window, detach \emph{only} the site \(i\) of the first fermionic leg, and expand the excited complement by the exact matrix-unit identity
\begin{equation}\label{eq:matrix-unit-id}
  \ee^{-a(H_K - B_i)}(1 - P_i)
  = \sum_{v \colon E_v > 0} \ee^{-a E_v}\, U_v\,\ee^{-a(H_K - B_i)}\,U_v^\top,
\end{equation}
where \(E_v \ge (1 + n)/2\) for phonon number \(n\). Because \(\sum_{n \ge 0} \ee^{-a(1 + n)/2}\) is bounded independently of \(K\), projecting onto \(P_i\) costs less than \(10^{-31}\) relative to the original heat trace. Off-site pairs annihilate under \(P_i c_{i\sigma} P_i = 0\), while same-site pairs factor out the environment and produce the exact compressed amplitude \(\sum_{n = 0}^K W(r)_{n0} W(-r)_{n0} \ee^{-(1/2 + n\omega)u}\) multiplying \(\tau_i^\pm\), converging uniformly on \(u \ge 0\) to \(M(u)\). Averaging over bins and using \(\sum M_{ij}^2 = B\) recovers \(A_x\) and then \(A'_x\), proving~\eqref{eq:two-to-one}.

\subsection{Effective link exchange}\label{subsec:cond-sw}

On each site \(i\), set \(X_i = \tau_i^+ + \tau_i^-\), \(Y_i = \tau_i^+ - \tau_i^-\) (real skew-symmetric), and \(Z_i = Q_i\) acting as the identity on all displaced oscillator levels. All three vanish on singly occupied states and satisfy \(X_i Y_i = -Z_i\) on the full finite-section space, while charge conservation implies \(\langle Y_i Y_j \rangle = -\langle X_i X_j \rangle\). Following the local Schrieffer--Wolff strategy~\cite{bdl2011} (here proved directly with cutoff-uniform bounds for unbounded local oscillators), for each unordered hopping bond \(e = (i, j)\) with hopping matrix \(T_e\) carrying \(-w_e\) and two-site projector \(P_e = P_i P_j\), define the local resolvent generator
\begin{equation}\label{eq:sw-gen}
  M_e = \bigl(1 + \omega(N_i + N_j)\bigr)^{-1} T_e P_e,
  \qquad
  S_e = M_e - M_e^\top,
  \qquad
  W_e = P_e T_e M_e,
\end{equation}
where \(N_i = b_i^\dagger b_i\). Expanding both hopping directions and both spin orders via the CAR gives the exact finite-cutoff second-order link identity
\begin{equation}\label{eq:exact-We}
  -W_e = w_e^2 \Bigl[B_K (Z_i Z_j - 1) - C_K (X_i X_j - Y_i Y_j)\Bigr] P_e,
\end{equation}
where \(B_K, C_K\) are the finite rectangular partial sums \(0 \le n_1, n_2 \le K\) of \(C_+, C_-\) in~\eqref{eq:virtual-amps}. Setting \(S = \sum_e S_e\), \(O_e = T_e P_e + P_e T_e\), \(R_e = T_e - O_e\), \(H_* = H_0 + t\sum_e R_e \ge 0\), and \(V_2 = [S, \sum_e (T_e - O_e/2)]\), orthogonal conjugation \(\mathcal{U}_s A = \ee^{s S} A \ee^{-s S}\) obeys
\begin{equation}\label{eq:sw-rem}
  \norm{\mathcal{U}_t H_K - H_* - t^2 V_2},\ 
  \norm{\mathcal{U}_{-t} H_* - H_K + t^2 V_2}
  \le 4 \times 10^{12}\, b\, t^3,
\end{equation}
where \(b\) is the number of edges; no norm of the unbounded atomic energy \(H_0\) appears after the exact cancellation \([S, H_0] = -\sum_e O_e\). We compare the inverse-rotated lower bound with the forward-rotated upper bound in a normalized aligned Fock state satisfying \(P_i = X_i = 1\) at every site. By Lemma~\ref{lem:local-cold} and \(\beta J \ge 100\), this yields the thermal variational inequality (for \(K\) large enough that \(\abs{B_K - C_+}, \abs{C_K - C_-} \le 10^{-40}\)):
\begin{equation}\label{eq:score-ineq}
  \sum_{e = (i, j)} w_e^2 \bigl(1 + \Delta\,\langle Z_i Z_j \rangle - 2\,\langle X_i X_j \rangle\bigr)
  \le 0.0101\,m V.
\end{equation}

To convert~\eqref{eq:score-ineq} into lower bounds on the intracell transverse moment \(X_* = \sum_{x, a, b} \langle X_{xa} X_{xb} \rangle\) (with \(Z_* = \sum_{x, a, b} \langle Z_{xa} Z_{xb} \rangle\) and \(U_* = m^2 V\)), define on each intercell neighbor \(j\) of a site \(i\) twice the Bell projector \(B_j\) onto \((|2, 0\rangle + |0, 2\rangle)/\sqrt{2}\). The algebraic identities \(B_j^2 = 2 B_j\) and \(B_j B_k B_j = B_j X_k^2\) (\(j \ne k\)) imply \(\sum_{j \sim i} \langle B_j \rangle \le D + 1\) for a star of degree \(D = 2 n m\), bounding the intercell terms from below via \(Z_*\). Setting \(\epsilon = 10^{-10}\), we obtain
\begin{equation}\label{eq:cell-moment}
  2\gamma X_*
  \ge \bigl[\gamma - 0.0202 - (4 n + 2)\epsilon\bigr] U_*
      + \bigl[\gamma\Delta - 2 n(\Delta - 1)\bigr] Z_*
      - \bigl[\gamma(\Delta - 1 + \epsilon) + 2\bigr] m V.
\end{equation}
For the three-site cell \(m = 3\), the algebraic inequality \(1 + a b + a c + b c \ge 0\) on \([-1, 1]^3\) gives the crucial odd-cell bound \(Z_* \ge (1 - 3\epsilon) V\); for the remaining three rows, \(Z_* \ge 0\) already suffices. Evaluating~\eqref{eq:cell-moment} yields the certified intracell lower bounds
\begin{equation}\label{eq:cell-moment-lower}
  \frac{X_*}{U_*} \ge
  \begin{cases}
    0.44   & \text{for } (n, m, \gamma, \omega) = (3, 3, 31/10, 1024),\\
    0.433  & \text{for } (n, m, \gamma, \omega) = (2, 4, 4, 1024),\\
    0.3801 & \text{for } m = 32,\ \omega = 1\ (n = 3, \gamma = 6 \text{ or } n = 2, \gamma = 4).
  \end{cases}
\end{equation}

Choosing the linearly corrected observable \(A'_x = A_x - t [S, A_x]\) (which satisfies \(\norm{A'_x - A_x} \le 10^{-14}\) for \(t \le 10^{-50}\)), the Jacobi identity cancels the \(O(t)\) commutator with \(H_0\) and leaves the residual first-order term \(t[A_x, [\sum_e R_e, A_x]]\), which is supported between high-sector projections on each edge and therefore contributes only \(O(t^3)\) in expectation by Lemma~\ref{lem:local-cold}. The averaged double commutator \(D = V^{-1} \sum_x \langle [A'_x, [H_K, A'_x]] \rangle\) is thus controlled by the exact second-order link operator~\eqref{eq:exact-We} up to \(10^{-20} t^2\) per cell:
\begin{equation}\label{eq:debit-bound}
  \frac{m U_* D}{J}
  \le \bigl[\gamma(1 + \Delta) + 2 n\bigr] X_*
      + \bigl[2 n\Delta - \gamma(1 + \Delta)\bigr] Z_*
      + \epsilon U_* + \frac{10^{-20}}{C_-} m V.
\end{equation}
In both three-dimensional rows (where \(2 n \Delta \le \gamma(1 + \Delta)\)), the \(Z_*\) coefficient is nonpositive, giving \(G = V^{-1}\sum_x \langle (A'_x)^2 \rangle \ge g_{\min}(m)\) (with \(g_{\min}(3) = 0.108\) and \(g_{\min}(32) = 0.09\)) and \(D \le 16.5\, J G\).

\subsection{Physical pair restoration}\label{subsec:cond-cubic}

For any real symmetric matrix \(F\), setting \(G(F) = \langle F^2 \rangle\) and \(D(F) = \langle [F, [H_K, F]] \rangle\), a scalar recursion on Boltzmann level pairs yields the sharp discrete time-average inequality (for all \(a \in \R\))
\begin{equation}\label{eq:discrete-h15}
  (2 a - a^2)\,G(F) - \frac{a^2 N s}{4}\,D(F) \le C_N(F, F).
\end{equation}
On the three-dimensional torus \(\Lambda = (\Z/L\Z)^3\) (\(d \ge 2\)), an explicit lattice current of divergence \(\delta_x - V^{-1}\), spreading unit mass from \(x\) to the uniform distribution across concentric cubes of side \(n_k = \min(2k + 1, L)\), has squared \(\ell^2\)-norm at most \(0.2825\), proving that the mean-zero Poisson solution \(\mathcal{L} \phi_x = \delta_x - V^{-1}\) satisfies \(\mathcal{D}(\phi_x) \le 0.2825\) uniformly in \(L\). Select \(N = \lfloor 100/(J s) \rfloor\) (so \(99 \le J N s \le 100\) and \(N s \le \beta\)) and average~\eqref{eq:discrete-h15} over \(F = A'_x - \bar{A}'\) (with \(\bar{A}' = V^{-1}\sum_x A'_x\) and \(D(\bar{A}') \ge 0\)). Combining~\eqref{eq:sampled-ir} and~\eqref{eq:two-to-one} then gives
\begin{equation}\label{eq:cubic-master}
  (2 a - a^2)\bigl(G - G(\bar{A}')\bigr) - \frac{a^2 N s}{4}\,D
  \le \frac{0.251 \times 0.2825}{m J N s} + 4 \times 10^{-12}.
\end{equation}
Evaluating~\eqref{eq:cubic-master} at \(a = 0.0024\) with \(G \ge g_{\min}(m)\) and \(D \le 16.5\,J G\) yields \(G(\bar{A}') \ge 0.004\), hence \(\langle \bar{A}^2 \rangle \ge 0.0039\) for the displaced uniform mode \(\bar{A} = (2 m V)^{-1}\sum_i (\tau_i^+ + \tau_i^-)\).

Finally, to restore the physical, undressed electronic pair operator \(P_K = (m V)^{-1}\sum_i d_{i, K}\), let \(L_- = (m V)^{-1}\sum_i \tau_i^-\) and decompose \(P_K = \ee^{-2 r^2} L_- + R\). Since \([L_-^\top, L_-] = +(m V)^{-2} Q_{\mathrm{tot}}\) has zero thermal expectation by Section~\ref{subsec:cond-glide}, positivity gives \(\langle L_-^\top L_- \rangle \ge \langle \bar{A}^2 \rangle \ge 0.0039\). Each summand \(R_i\) of \(R\) satisfies \(P_i R_i P_i = 0\) and \(\norm{R_i} \le 2\), while \(P_i\) commutes with \(L_-^\top\), so Lemma~\ref{lem:local-cold} gives \(\langle L_-^\top R \rangle \ge -8\times 10^5 t\). Keeping \(\langle R^\top R \rangle \ge 0\) (which covers coinciding sites without subtraction) yields
\begin{equation}\label{eq:bare-restore}
  \langle P_K^\dagger P_K \rangle
  \ge 0.0039\,\ee^{-4 r^2} - 1.6 \times 10^6\, t,
\end{equation}
which exceeds \(0.0038\) at \((m, \omega, r) = (3, 1024, 1/32)\) and \(0.00003\) at \((m, \omega, r) = (32, 1, 1)\) uniformly across all allowed periods \(L = 4k + 2\) and all \(\beta J \ge 100\) for sufficiently large \(K\).

%% file: stiffness.tex
\section{Positive-Temperature Superfluid Stiffness}\label{sec:stiffness}

We now remove the oscillator cutoff \(K \to \infty\) at fixed box, temperature, and Peierls field to complete Theorem~\ref{thm:setup}(3) and Theorem~\ref{thm:warm}(1), and then prove the three-dimensional winding and transverse-profile stiffness bounds in Theorem~\ref{thm:warm}(2).

\subsection{Hilbert--Schmidt Fock-space limit}\label{subsec:stiff-fock}

Fix \(\Lambda\), \(m\), and a real Peierls field \(A\). Because every hopping term connects two distinct sites and the electronic pair operator~\eqref{eq:undress} sums over all intermediate oscillator numbers prior to compression, the finite-section Hamiltonians \(H_K(A)\) form a nested Galerkin compression family on the countable basis \(\Omega\). For a complex Hermitian matrix \(H_K(A)\), passing to its real doubled representation \(\widetilde{H}_K(A)\) on \(\mathcal{H}_K \oplus \mathcal{H}_K\) preserves symmetry and doubles the partition trace: \(\Tr\exp(-\beta \widetilde{H}_K(A)) = 2 Z_K(\beta, A)\).

Let \(E_K(s) = \iota_K(\ee^{-s H_K(0)}) \in \mathcal{K} = \ell^2(\Omega \times \Omega; \R)\) denote the zero-extended heat kernel at time \(s > 0\). For any \(K \le M\), expanding each normalized eigenvector of \(H_K(0)\) in the eigenbasis of \(H_M(0)\) and applying the exponential tangent inequality shows that \(Z_K(2 s)\) is nondecreasing in \(K\) and controls the Hilbert--Schmidt distance:
\begin{equation}\label{eq:hs-cauchy}
  \norm{E_K(s)}_{\mathcal{K}}^2 = Z_K(2 s) \le \langle E_K(s), E_M(s) \rangle_{\mathcal{K}},
  \qquad
  \norm{E_M(s) - E_K(s)}_{\mathcal{K}}^2 \le Z_M(2 s) - Z_K(2 s).
\end{equation}
On the other hand, applying the trace tangent bound to the bounded hopping part (total norm at most \(16\abs{t} b\) for \(b\) edges) against the exact free oscillator partition function produces the cutoff-independent majorant
\begin{equation}\label{eq:trace-majorant}
  Z_K(s) \le \ee^{16 s \abs{t} b} \Bigl(\frac{4}{1 - \ee^{-s\omega}}\Bigr)^{m V}
  \qquad (\forall s > 0,\ K \in \Nat).
\end{equation}
Consequently, \(Z_K(s)\) increases to a strictly positive finite limit \(Z(s) = Z(s, 0)\), and \(E_K(s)\) converges in \(\mathcal{K}\) to a symmetric kernel \(U(s)\) obeying \(Z(s) = \sum_{i \in \Omega} U(s)_{ii} = \norm{U(s/2)}_{\mathcal{K}}^2 > 0\) and the unconditional semigroup identity \(U(s + u)_{ij} = \sum_{k \in \Omega} U(s)_{ik} U(u)_{kj}\). Bounding the second-order Taylor remainder by the cutoff-uniform second moment of \(H_K(0)\) on each fixed finite-section basis vector proves that \((U(s)_{xy} - \delta_{xy})/s \to -H_K(0)_{xy}\) as \(s \downarrow 0\) for all \(x, y \in \mathcal{H}_K\). The identical argument applied to the real doubled matrices \(\widetilde{H}_K(A)\) on \(\widetilde{\mathcal{K}}\) yields the doubled semigroup \(\widetilde{U}_A(\beta)\) with \(2 Z(\beta, A) = \sum_i \widetilde{U}_A(\beta)_{ii} = \norm{\widetilde{U}_A(\beta/2)}_{\widetilde{\mathcal{K}}}^2 > 0\) for every real field \(A\).

For any compatible family of observables \(B_K\) uniformly bounded in operator norm, left multiplication on \(\mathcal{K}\) converges strongly to a bounded linear operator \(B\) on \(\mathcal{K}\), sending zero-field finite-cutoff thermal expectations to \(\langle G, B G \rangle_{\mathcal{K}}/Z\) with \(G = U(\beta/2)\). In particular, \(\rho_L(\beta) = \lim_{K \to \infty} \langle P_K^\dagger P_K \rangle = \norm{P G}_{\mathcal{K}}^2 / Z \ge \rho_{\min}\) inherits~\eqref{eq:bare-restore}, exact half filling \(\langle G, Q G \rangle_{\mathcal{K}}/Z = 0\) inherits Section~\ref{subsec:cond-glide}, and the electronic pair correlations~\eqref{eq:cutoff-limits} converge at every displacement \(z \in \Z^n\).

To prove \(C^\infty\) smoothness of the free energy \(s \mapsto F(\beta, s A)\) without interchanging derivatives with an unproved limit, we extend \(s \mapsto \Tr\exp(-\beta H_K(s A))\) to complex \(s \in \C\) as a family of entire functions. A dimension-free trace bound on bounded non-self-adjoint perturbations gives a locally uniform bound in \(K\) on horizontal strips around \(\R\). By Vitali normality for locally bounded holomorphic families, the real-axis limit \(s \mapsto Z(\beta, s A)\) is real analytic and strictly positive, so \(F(\beta, s A) = -\beta^{-1}\log Z(\beta, s A)\) is \(C^\infty\) on \(\R\). Moreover, exact many-body gauge conjugation (rotating each occupation state by half the pair phase per electron) identifies a uniform field \(s\) on all \(j\)-links with a single-seam twist \(L s A_j^{\mathrm{seam}}\) at every cutoff \(K\) and hence in the limit \(K \to \infty\).

\subsection{Finite-angle winding stiffness}\label{subsec:stiff-wind}

In three dimensions under \(\beta J \ge 100\) and \(\beta \le L\), set the natural winding-angle scale
\begin{equation}\label{eq:winding-u}
  u = \frac{1}{\sqrt{m \beta J L}}.
\end{equation}
We bound the seam-twist stiffness \(\Upsilon_L(\beta)\) from below by detecting a macroscopic partition-function loss at the explicit finite angle \(\theta_0 = 40000\,u\), avoiding any differentiation inside a Trotter product limit.

Fix an axis \(a \in \{1, 2, 3\}\), and consider the uniform plane profiles \(\pi_i(x) = L^{-2}\mathbf{1}_{x_a = i}\) on layers \(i \in \Z/L\Z\). Using the two-time infrared form \(Q_w\) from Proposition~\ref{prop:two-time-ir} with long time windows covering a fixed fraction of \(\beta\), two transverse reflections across planes parallel to \(a\) suppress contact terms by the transverse area \(L^2\). For both three-dimensional models (high and unit frequency alike), combining the common uniform-mode lower bound \(Q_w(\text{uniform}) \ge 0.0038\) (for the two-time displaced pair form, distinct from the Franck--Condon-suppressed physical pair density in Table~\ref{tab:models}) with \(\beta \le L\) yields, for all sufficiently large finite cutoffs \(K\),
\begin{equation}\label{eq:slab-plates}
  0.003 \le \mathrm{Cov}_Q(\pi_i, \pi_j) \le 3,
  \qquad
  \mathrm{Cov}_Q(\pi_i - \pi_j, \pi_s - \pi_t) \le 2 u^2.
\end{equation}
In words, any two parallel planes are strongly polarized together at level \(\ge 0.003\), while differences between distinct planes fluctuate only at scale \(O(u^2)\).

Now view the periodic torus as the reflection double joined across two antipodal seams \(x_a = o - 1\) and \(x_a = o + d\) (Figure~\ref{fig:model}(b)), and grade finite-mesh crossing histories by the net electron number transported across each seam in pair units (oscillators carry zero charge). In the real Fourier representation of the reflection double, placing pair phase \(\theta\) on the single seam \(x_a = o - 1\) weights each crossing history by \(\cos(\theta\, q_{\mathrm{near}})\), where \(q_{\mathrm{near}}\) is the net transported pair charge across the near cut; in the continuous-time Trotter limit this Fourier transform converges to the physical Peierls partition function \(Z_K(\beta, \theta A_a^{\mathrm{seam}})\).

Inserting the plane-averaged pair operators on the two seams produces an eight-label crossing trace whose norm is controlled relative to \(Z_K(\beta, 0)\): at sufficiently large Trotter order, each individual eight-label squared norm is bounded by \(2 m^8 Z_K(\beta, 0)\) and the weighted double insertion is bounded by \(10^{16} Z_K(\beta, 0)\). Because moving a pair across the near seam shifts \(q_{\mathrm{near}}\) by \(\pm 1\), the strong layer correlation and small layer difference~\eqref{eq:slab-plates} force a quantitative loss in the real cosine overlap at angle \(\theta_0 = 40000\,u\) for all sufficiently large \(K\):
\begin{equation}\label{eq:finite-angle-loss}
  Z_K(\beta, 0) - Z_K(\beta, \theta_0 A_a^{\mathrm{seam}})
  \ge \frac{1}{2} \times 10^{-24}\, Z_K(\beta, 0),
\end{equation}
alongside the reflection-positivity peak \(Z_K(\beta, \theta A_a^{\mathrm{seam}}) \le Z_K(\beta, 0)\) and the dyadic doubling inequality
\begin{equation}\label{eq:dyadic-double}
  Z_K(\beta, 0) - Z_K(\beta, 2\theta A_a^{\mathrm{seam}})
  \le 4\bigl(Z_K(\beta, 0) - Z_K(\beta, \theta A_a^{\mathrm{seam}})\bigr)
  \qquad (\forall \theta \in \R).
\end{equation}
Passing to the cutoff limit \(K \to \infty\) preserves~\eqref{eq:finite-angle-loss} and~\eqref{eq:dyadic-double} for the smooth limiting partition function \(W(\theta) = Z(\beta, \theta A_a^{\mathrm{seam}})\).

\begin{proposition}[Winding and transverse stiffness]\label{prop:stiff-final}
Under the hypotheses of Theorem~\ref{thm:warm}(2), for every axis \(a \in \{1, 2, 3\}\),
\begin{equation}\label{eq:helicity-bound}
  \Upsilon_L(\beta)
  = \frac{1}{L}\left.\frac{\dd^2}{\dd s^2} F(\beta, s A_a^{\mathrm{seam}})\right\vert_{s = 0}
  \ge 10^{-34} m J.
\end{equation}
Moreover, for every profile \(f \colon \Lambda \to \R\) constant along axis \(a\),
\begin{equation}\label{eq:transverse-compare}
  L^3\, Z(\beta, s A_a^f) \le \sum_{x \in \Lambda} Z\bigl(\beta, L s f(x)\, A_a^{\mathrm{seam}}\bigr)
  \qquad (\forall s \in \R),
\end{equation}
which yields \(\partial_s^2 F(\beta, s A_a^f)\vert_{s = 0} \ge \Upsilon_L(\beta) \sum_{x \in \Lambda} f(x)^2\).
\end{proposition}

\begin{proof}[Sketch of proof]
Iterating~\eqref{eq:dyadic-double} on \(g(\theta) = W(0) - W(\theta)\) (which satisfies \(g(0) = g'(0) = 0\) by the peak property) yields \(g(\theta_0) \le \frac{1}{2} g''(0)\,\theta_0^2\). Combining this with~\eqref{eq:finite-angle-loss} and \(\theta_0^2 = (40000)^2 / (m \beta J L)\) gives
\begin{equation*}
  \frac{\dd^2}{\dd s^2} F(\beta, s A_a^{\mathrm{seam}})\Big|_{s = 0}
  = \frac{g''(0)}{\beta W(0)}
  \ge \frac{10^{-24}}{(40000)^2}\, m J L
  \ge 10^{-34} m J L,
\end{equation*}
proving~\eqref{eq:helicity-bound}. For an arbitrary profile \(f\) constant along axis \(a\), reflecting across planes parallel to \(a\) applies a three-matrix complex arithmetic reflection inequality (using particle--hole and complex conjugation covariance of directed links), showing that \(Z_K(\beta, s A_a^f)\) is bounded by the arithmetic average over the \(L^2\) transverse lines of the corresponding uniform fields \(s f(x) e_a\). Using exact gauge equivalence \(Z_K(\beta, s f(x) e_a) = Z_K(\beta, L s f(x) A_a^{\mathrm{seam}})\) and taking \(K \to \infty\) establishes~\eqref{eq:transverse-compare}. Comparing second derivatives at \(s = 0\) (where both sides agree and have vanishing first derivative) gives
\begin{equation*}
  L^3 \frac{\dd^2}{\dd s^2} F(\beta, s A_a^f)\Big|_{s = 0}
  \ge \Bigl(\sum_{x \in \Lambda} L^2 f(x)^2\Bigr) \frac{\dd^2}{\dd s^2} F(\beta, s A_a^{\mathrm{seam}})\Big|_{s = 0}
  = L^3\,\Upsilon_L(\beta)\sum_{x \in \Lambda} f(x)^2,
\end{equation*}
which cancels \(L^3\) and completes Theorem~\ref{thm:warm}.
\end{proof}

\paragraph{Relation to earlier stiffness bounds.}
The parallel-plane reflection inequality~\eqref{eq:transverse-compare} and resulting curvature bound closely overlap Goel's transverse response comparison~\cite[Theorem~1.1 and Proposition~4.1]{goel2026hubbard} for reflection-positive purely electronic Hubbard cells (which also reflects across planes parallel to the field axis, averaging uniform free energies rather than partition functions; \cite[Theorem~1.5]{goel2026hubbard} additionally proves \(hc/(2e)\) flux periodicity up to exponentially small finite-volume errors with barriers of order \((t')^2 L\) in terms of the intercell hopping amplitude \(t'\) in three dimensions, which we do not treat here). Likewise, the passage from macroscopic two-time pairing to positive uniform twist stiffness~\eqref{eq:helicity-bound} parallels Cao's Master Theorem~B~\cite[Appendix~F]{cao2026}; here we derive the finite-angle partition-function defect~\eqref{eq:finite-angle-loss} and dyadic doubling bound~\eqref{eq:dyadic-double} at finite cutoff, pass both inequalities through the infinite-phonon-number limit \(K \to \infty\) by partition-function convergence, and extract the limiting curvature using the Vitali \(C^\infty\) smoothness established in Section~\ref{subsec:stiff-fock}.

%% file: zerotemp.tex
\section{Zero-Temperature Superconducting Phase}\label{sec:zerotemp}

In two dimensions, the single-site torus Green function diverges logarithmically with \(L\), so the three-dimensional finite-temperature lower bound of Section~\ref{sec:condensate} no longer closes (consistent with the general absence of positive-temperature superconducting ODLRO in two-dimensional lattice fermion models with continuous \(U(1)\) symmetry~\cite{hohenberg1967,komatasaki1992}). In this section we prove Theorem~\ref{thm:cold} across all four models (2D and 3D, high and unit frequency), handling arbitrary joint filters along which \(L \to \infty\) (even \(d\)) and \(\beta \to \infty\) at unrestricted relative rates after cutoff removal.

\subsection{Planar random-walk smearing}\label{subsec:zero-planar}

On the two-dimensional torus \(\Lambda = (\Z/L\Z)^2\), replace the full-box uniform subtraction of Section~\ref{subsec:cond-cubic} by a finite-degree random-walk decomposition indexed by an arbitrary integer \(N \ge 1\). Let \(P_{\mathrm{rw}}\) denote the simple symmetric nearest-neighbor random-walk matrix on \(\Lambda\) (so \(\mathcal{L} = 4(I - P_{\mathrm{rw}})\)). For any exponent \(p > 0\), let \(K_{p, N} = \sum_{k = 0}^{N} \frac{(p)_k}{k!}\,P_{\mathrm{rw}}^k\) be the degree-\(N\) truncation of \((I - P_{\mathrm{rw}})^{-p}\), where \((p)_k = p(p + 1)\cdots(p + k - 1)\) is the rising factorial. Define the slow smearing kernel \(S_N = K_{1/4, N}\) and the fast difference kernel \(F_N = (I - P_{\mathrm{rw}})\,K_{3/4, N}\). Because the truncated convolutions of \((1/4)_k/k!\) and \((3/4)_k/k!\) reproduce \((1)_k/k! = 1\) through degree \(N\) and vanish above degree \(2 N\), exact telescoping gives
\begin{equation}\label{eq:walk-decomp}
  F_N S_N = I - R_N,
\end{equation}
where \(R_N\) is a symmetric probability kernel supported on random-walk steps of length \(N + 1\) through \(2 N + 1\). The infrared estimate acts on \(F_N\), not on \(S_N\): the explicit potential \(\phi_N = \frac{1}{4} K_{3/4, N}\) satisfies \(\mathcal{L}\phi_N = F_N\) and, comparing \(F_N K_{3/4, N}\) against \(K_{1/2, 2 N + 1}\), obeys the uniform Dirichlet bound \(\mathcal{D}(\phi_N) \le 0.33\) whenever \(d \ge 2 N + 2\). Meanwhile, by the central-binomial diffusion estimate on \(\Lambda\), whenever \(d \ge 4 N + 2\) the remainder satisfies the uniform pointwise decay
\begin{equation}\label{eq:residue-diffuse}
  R_N(x, y) \le \frac{1}{\sqrt{3 N + 1}}
  \qquad (\forall x, y \in \Lambda),
\end{equation}
so the total probability mass \(\sum_{y \in B} R_N(x, y) \le \abs{B}/\sqrt{3 N + 1}\) placed on any fixed finite neighborhood \(B\) vanishes as \(N \to \infty\).

Because the slow kernel \(S_N\) is held fixed before sending \(L\) and \(\beta\) to infinity, the spatially smeared operators \(B_z = \sum_{x \in \Lambda} S_N(z, x) A'_x\) involve only bounded neighborhoods, and their spatial-average double commutator \(E = V^{-1}\sum_{z \in \Lambda} \langle [B_z, [H_K, B_z]] \rangle\) satisfies the uniform bound \(E \le 17.7\, J G\) alongside \(D \le 16.5\, J G\) and \(G \ge g_{\min}(m)\), where \(g_{\min}(4) = 0.108\) and \(g_{\min}(32) = 0.09\), for both two-dimensional rows (\(m = 4, \gamma = 4, \omega = 1024\) and \(m = 32, \gamma = 4, \omega = 1\)). Applying the two-time infrared bound~\eqref{eq:sampled-ir} to the fast kernel \(F_N\) (with potential \(\phi_N\)) together with~\eqref{eq:walk-decomp} and a mixed-time comparison yields a uniform finite-range lower bound: whenever \(d \ge 2 N + 2\), \(\beta \ge 2 \times 10^7\), and \(\beta J \ge 10^{14}(N + 1)^2\), at sufficiently large cutoff \(K\),
\begin{equation}\label{eq:planar-residue}
  \frac{1}{V} \sum_{x, y \in \Lambda} R_N(x, y)\,\langle A'_x A'_y \rangle \ge 0.007,
\end{equation}
with no upper bound on either \(L\) or \(\beta\).

To upgrade cell-averaged correlations \(\langle A_x A_y \rangle\) to every individual pair of orbitals \((a, b) \in \{0, \dots, m - 1\}^2\), consider for any distinct orbitals \(a \ne u\) in cell \(x\) the antisymmetric two-orbital pair projector. By local stability of the effective intracell exchange at \(\beta J \ge 10^{17}\) and sufficiently large cutoff \(K\), the thermal expectation of this antisymmetric projector is bounded by \(10^{-10}\). Consequently, for all distinct cells \(x \ne y\) and all orbital indices \(a, b, u\),
\begin{equation}\label{eq:orbital-align}
  \abs{\langle X_{xa} X_{yb} \rangle - \langle X_{xu} X_{yb} \rangle} \le 10^{-4},
  \qquad
  \bigl\lvert \langle A_x A_y \rangle - \tfrac{1}{4}\langle X_{xa} X_{yb} \rangle \bigr\rvert \le 5 \times 10^{-5}.
\end{equation}

\subsection{Pointwise off-diagonal long-range order}\label{subsec:zero-pointwise}

Let \((\mathcal{F}, D, \beta)\) be any proper joint limit with \(D \to \infty\) (even) and \(\beta \to \infty\). At each finite box, take the local phonon-number truncation \(K \to \infty\) first. Because the electronic pair correlations, local stresses, and real-time current commutators are uniformly bounded (and the current commutators are equicontinuous in real time by Section~\ref{subsec:zero-rt} below), Tychonoff compactness on the countable product over displacements \(z \in \Z^n\), orbital pairs, and rational times yields a finer proper joint limit \(\mathcal{G} \le \mathcal{F}\) on which all local data converge pointwise, proving Theorem~\ref{thm:cold}(1).

Along any locally convergent pair limit \(u_{ab}(z) = \lim_{\mathcal{F}} \langle d_{0a}^\dagger d_{zb} \rangle_{\beta, L}\) (\(z \ne 0\)), introduce the real physical pair quadrature \(B_{i, K} = \tfrac{1}{2}(d_{i, K}^\dagger + d_{i, K})\). By charge conservation and off-site commutation, \(\langle d_{(0,a),K}^\dagger d_{(z,b),K} \rangle_{\beta, L, K} = 2\langle B_{(0,a),K} B_{(z,b),K} \rangle_{\beta, L, K}\) for every \(z \not\equiv 0 \pmod L\); passing to a finer joint filter on which the Franck--Condon-rescaled physical quadrature correlation \(\widetilde{C}_{ab}(z) = \lim \ee^{4 r^2} \langle B_{(0,a)} B_{(z \bmod L, b)} \rangle_{\beta, L}\) converges for all \(z \in \Z^n\) (including \(z = 0\)) yields \(u_{ab}(z) = 2\ee^{-4 r^2} \widetilde{C}_{ab}(z)\) identically for every \(z \ne 0\). In 2D, applying~\eqref{eq:planar-residue} with arbitrarily large \(N\) and the diffusion bound~\eqref{eq:residue-diffuse} together with~\eqref{eq:orbital-align} shows that \(\widetilde{C}_{ab}(z) \ge 0.003\) holds frequently along the cofinite filter on \(\Z^2\); in 3D, combining the displaced uniform-mode bound \(0.0039\) from Section~\ref{subsec:cond-cubic} with finite-list averaging and~\eqref{eq:orbital-align} yields the same frequent bound \(\widetilde{C}_{ab}(z) \ge 0.003\) along the cofinite filter on \(\Z^3\).

To upgrade frequent persistence to \emph{uniform convergence in every direction}, we combine two ingredients. First, we test the individual-orbital two-time infrared bound derived from the weak like-orbital channel \(\xi t\) in~\eqref{eq:seam-channel} (replacing \(t\) by \(\xi t\) in the intercell bond estimate, rather than applying the orbital-sum bound of Section~\ref{sec:condensate}) against balanced orbital-difference dipole sources. For every axis \(i \in \{1, \dots, n\}\) and tolerance \(\varepsilon > 0\), there exists \(M(\varepsilon)\) such that the arithmetic mean of the backward lattice differences \(\widetilde{C}_{ab}(z_k) - \widetilde{C}_{ab}(z_k - e_i)\) over any \(M + 1\) distinct displacements avoiding \(\{0, e_i\}\) has magnitude strictly less than \(\varepsilon\). Hence \(\lim_{z \to \infty} (\widetilde{C}_{ab}(z) - \widetilde{C}_{ab}(z - e_i)) = 0\) along the cofinite filter for every axis \(i\), and by finite telescoping \(\lim_{z \to \infty} (\widetilde{C}_{ab}(z) - \widetilde{C}_{ab}(z - v)) = 0\) for every fixed shift \(v \in \Z^n\). Second, because vanishing first differences alone do not exclude slow logarithmic oscillations such as \(\sin(\log(1 + \norm{z}))\), we invoke a parallelogram relaxation bound on finite spatial averages \(u_p(z) = \abs{R}^{-1}\sum_{j \in R} \widetilde{C}_{ab}(z - p_j)\) over nonempty finite displacement lists \(p \colon R \to \Z^n\): the squared oscillation \((u_p(z) - u_p(w))^2\) is bounded by \(400\bigl(E(p) - E(p \sqcup (p + z - w))\bigr)\), where \(E(p) = \abs{R}^{-2}\sum_{j, k \in R} \widetilde{C}_{aa}(p_k - p_j) \ge 0\) is the limiting mean-square correlation of the averaged pair operator and \(\sqcup\) denotes multiplicity-preserving list concatenation. Choosing a finite list \(p\) with \(E(p)\) within \(\varepsilon^2 / 400\) of its infimum over all nonempty finite lists yields \(\sup_{z, w \in \Z^n} \abs{u_p(z) - u_p(w)} \le \varepsilon\). Since \(\widetilde{C}_{ab}(z) - u_p(z) \to 0\) along the cofinite filter, \(\widetilde{C}_{ab}\) is cofinite Cauchy and converges to a single constant \(c_{\mathrm{int}} \ge 0.003\). Restoring the Franck--Condon pair factor gives \(\lim_{z \to \infty} u_{ab}(z) = 2\ee^{-4 r^2} c_{\mathrm{int}} \ge 0.006\,\ee^{-4 r^2}\), proving Theorem~\ref{thm:cold}(2).

\subsection{Real-time dynamics and Matsubara monotonicity}\label{subsec:zero-rt}

To establish Theorem~\ref{thm:setup}(4) and the imaginary-frequency transverse kernel properties in Theorem~\ref{thm:cold}(3), we isolate finite supports directly without needing any norm of the unbounded on-site atomic Hamiltonian \(H_0 = \sum_i h_i\). For any finite site set \(S\) of cardinality at most \(64\), form the decoupled Hamiltonian \(H_{K, S}\) by deleting from \(H_K(0)\) all hopping bonds (both intracell and intercell) that touch \(S\), while retaining \(H_0\) intact. Because \(H_{K, S}\) splits into the on-site atomic Hamiltonian on \(S\) plus an exterior Hamiltonian commuting with every observable supported on \(S\), the decoupled evolution preserves support on \(S\) and commutes with observables localized on disjoint supports. Since the deleted hopping bonds have bounded norm independent of phonon rank \(K\) and bounded incidence degree, induction on the graph distance separating two supports proves the cutoff-uniform Lieb--Robinson bound \(\norm{[\tau_s(A), B]} \le 2\norm{A}\norm{B}\,2^{-\mathrm{dist}(A, B)}\ee^{\abs{s}}\) for all \(s \in \R\). On a finite periodic box \(\Lambda\), the undamped real-time current commutator therefore obeys \(\abs{\mathcal{L}_{ij, K}(z, s)} \le 8\,2^{-\mathrm{dist}_L(z)}\ee^{\abs{s}}\) (with centered torus distance \(\mathrm{dist}_L(z)\)). At any fixed imaginary frequency \(\ii\eta\) (\(\eta > 0\)), choosing \(0 < b \le 1\) with \(2 b \le \eta\) yields the cutoff-, volume-, and temperature-uniform damped integrable envelope
\begin{equation}\label{eq:damped-lr}
  \ee^{-\eta s}\,\abs{\mathcal{L}_{ij, K}(z, s)}
  \le 8\,\ee^{-b\,\mathrm{dist}_L(z)/2}\,\ee^{-b s}
  \qquad (s \ge 0),
\end{equation}
which passes unchanged to \((z, s) \in \Z^n \times [0, \infty)\) in every local limit.

At fixed finite box, approximating \(\cos(s E)\) and \(\sin(s E)\) by polynomials in the unit-time heat kernel \(\ee^{-H_K(0)}\) (controlled at high energies by the cutoff-uniform first oscillator moment) proves strong convergence of the real and imaginary parts of \(\ee^{\ii s H_K(0)}\) on \(\mathcal{K}\) to a strongly continuous unitary group \(C(s) + \ii S(s)\) satisfying the group law, isometry \(\norm{C(s)u - S(s)v}^2 + \norm{S(s)u + C(s)v}^2 = \norm{u}^2 + \norm{v}^2\), and strong differentiation at \(s = 0\) recovering \(\ii \lim_{\ell \to \infty} H_\ell(0) u\) on every finite-section vector \(u \in \mathcal{K}\). This proves the dynamical part of Theorem~\ref{thm:setup}(4); combining the group law with a commutator-energy bound on the current operators yields a uniform-in-\((K, L, \beta)\) Lipschitz modulus in real time \(s\) for \(\mathcal{L}_{ij}(\beta, L; z, s)\) at sufficiently low temperature, ensuring convergence of the Laplace-transformed Kubo integral along every joint local limit.

In any limiting record \((T, L)\) obtained along \(\mathcal{F}\), absolute summability and integrability from~\eqref{eq:damped-lr} justify interchanging the spatial sum and time integral in~\eqref{eq:K-static}. In the finite-box eigenbasis \(\{(E_a, |a\rangle)\}\) of \(H_K(0)\) with Boltzmann weights \(p_a = \ee^{-\beta E_a}/Z_K(\beta, 0)\), the real-time Laplace integral has spectral representation
\begin{equation}\label{eq:abel-spectral}
  \int_0^\infty \ee^{-\eta s}\,\mathcal{L}_{jj, K}(z, s)\,\dd s
  = \sum_{a, b} (p_a - p_b)\frac{E_b - E_a}{(E_b - E_a)^2 + \eta^2}\,
    \langle a | J_{j, 0} | b \rangle \langle b | J_{j, z} | a \rangle.
\end{equation}
For an individual off-site displacement \(z \ne 0\), the cross-matrix product in~\eqref{eq:abel-spectral} need not be nonnegative. Instead, at each allowed wave number \(p_L \in (2\pi/L)\Z\), summing the two nonnegative self-responses of the cosine and sine transverse profiles \(J_{j, \cos}(p_L) = \sum_x \cos(p_L x_i)\,J_{j, x}\) and \(J_{j, \sin}(p_L) = \sum_x \sin(p_L x_i)\,J_{j, x}\) (\(i \ne j\)) and dividing by the number of cells \(V\) reproduces the spatial Fourier transform by translation invariance and carries the nonnegative spectral weight \(V^{-1}\bigl(\abs{\langle a | J_{j, \cos}(p_L) | b \rangle}^2 + \abs{\langle a | J_{j, \sin}(p_L) | b \rangle}^2\bigr) \ge 0\). Consequently, the paramagnetic subtraction is nonincreasing in \(\eta > 0\) and \(\eta \mapsto K_j(p e_i, \ii\eta)\) is nondecreasing on \((0, \infty)\) in every finite box and hence in every local limit. Moreover, at discrete Matsubara harmonics \(\eta_k = 2\pi k / \beta\), this integral coincides with the thermal-circle Fourier coefficient of the imaginary-time current correlation. Write the Hermitian physical current as \(J_{j, x} = \ii X_{j, x}\) in terms of the real skew-symmetric operator \(X_{j, x} = \frac{1}{2}(M_{j, x}^\top - M_{j, x})\). Reflecting across planes normal to the transverse axis \(i \ne j\) sends \(X_{j, x}\) to its transpose on the reflected half and proves that the constant transverse profile maximizes the paramagnetic response at every nonzero Matsubara harmonic, yielding the finite-box minimum at \(p = 0\). Rounding the wave number to \(p_L \in (2\pi/L)\Z\) and the imaginary frequency to \(\eta_\beta \in (2\pi/\beta)\Z_{>0}\) passes this inequality to the local limit:
\begin{equation}\label{eq:matsubara-min}
  K_j(0, \ii\eta) \le K_j(p e_i, \ii\eta)
  \qquad (\forall i \ne j,\ p \in \R,\ \eta > 0).
\end{equation}
Because \(\eta \mapsto K_j(p e_i, \ii\eta)\) is nondecreasing on \((0, \infty)\) and \(p \mapsto K_j(p e_i, \ii\eta)\) is continuous at every fixed \(\eta > 0\) (by the summable spatial envelope~\eqref{eq:damped-lr}), any \(\eta\)-uniform optical lower bound \(K_j(0, \ii\eta) \ge c\) immediately implies: (i) \(K_j^{\mathrm{st}}(p) = \inf_{\eta > 0} K_j(p e_i, \ii\eta) = \lim_{\eta \downarrow 0} K_j(p e_i, \ii\eta) \ge c\) exists for every \(p \in \R\); (ii) \(K_j^{\mathrm{st}}(0) \le K_j^{\mathrm{st}}(p) \le K_j(p e_i, \ii\eta)\) for all \(\eta > 0\); and hence (iii) sending \(p \to 0\) at arbitrary fixed \(\eta > 0\) squeezes \(\lim_{p \to 0} K_j^{\mathrm{st}}(p) = K_j^{\mathrm{st}}(0) = \lim_{\eta \downarrow 0} K_j(0, \ii\eta) \ge c\).

\subsection{Ward identity for a bipolar rod}\label{subsec:zero-ward}

It remains to prove the \(\eta\)-uniform optical lower bound \(K_j(0, \ii\eta) \ge 10^{-8} m J\) for every fixed \(\eta > 0\) and every stress/current limit \((T, L)\) obtained along a proper joint filter \(\mathcal{F}\). To supply convergent pair correlations alongside \((T, L)\) without changing \((T, L)\), pass to a common refinement \(\mathcal{F}' \le \mathcal{F}\) that incorporates cutoff removal \(K \to \infty\) at each finite box and carries both \((T, L)\) and a locally convergent rescaled pair-quadrature limit \(\widetilde{C}_{ab}\).

On any finite box with cutoff \(K\) and real cell profile \(f \colon \Lambda \to \R\), define the charge operator \(Q_f = \frac{1}{2}\sum_{x, a} f_x Q_{xa}\) (factor \(1/2\) matching pair charge units) and forward discrete gradient \((\nabla_k f)_x = f(x + e_k) - f(x)\). Under the current convention of Section~\ref{subsec:model-cutoff}, the discrete continuity equation reads \([H_K, Q_f] = +\ii \sum_{x, k} (\nabla_k f)_x J_{k, x}\). Differentiating with respect to the Peierls field and integrating against \(\ee^{-\eta s}\) gives the exact finite-box Ward identity
\begin{equation}\label{eq:ward-finite}
  \sum_{x, k} (\nabla_k f)_x^2\,\langle T_{k, x} \rangle
  - \int_0^\infty \ee^{-\eta s}
    \im\,\Bigl\langle \Bigl[\sum_{x, k} (\nabla_k f)_x J_{k, x},\ \sum_{y, l} (\nabla_l f)_y J_{l, y}(s)\Bigr] \Bigr\rangle\,\dd s
  = D_\eta(Q_f),
\end{equation}
where the screened density form \(D_\eta(Q_f)\) is the nonnegative imaginary-frequency bilinear form
\begin{equation}\label{eq:screened-form}
  D_\eta(Q_f)
  = \sum_{a, b} (p_a - p_b) \frac{\eta^2 (E_b - E_a)}{(E_b - E_a)^2 + \eta^2}\,\abs{\langle a | Q_f | b \rangle}^2.
\end{equation}

To bound \(D_\eta(Q_f)\) from below using pointwise superconducting ODLRO~\eqref{eq:cold-odlro} along \(\mathcal{F}'\), fix a finite support box \(S \subset \Z^n\), a tolerance \(\delta > 0\), and a Gaussian smoothing width \(a \ge \max(131072, \eta^{-1})\). Form a spatial average of distant skew pair operators \(Y\) smoothed initially with Gaussian width \(b = 3/\delta\) to obtain a slowly varying operator \(M\); letting \(\mathcal{G}_a\) denote real-time Gaussian smoothing of width \(a\), pointwise ODLRO guarantees that \(\langle Y_{z i}\,\mathcal{G}_a(M) \rangle \le -0.01\) simultaneously for every \(z \in S\) and every orbital \(i\) (negative because \(Y\) is skew-symmetric). Analytic continuation in a complex time strip controls \([H_K, M]\) without invoking any norm of \(H_0\). Testing a Gaussian-filtered Cauchy--Schwarz inequality on the commutator between \(\mathcal{G}_a(Q_f M)\) and the centered pair source \(\mathcal{B}_f\) mixed by \(f\) compares the local signal \(\sum_x f_x^2\) against the screened density form \(D_\eta(Q_f)\) and the two-time infrared bound \(p > 0\) of \(f\): for every prescribed error \(\varepsilon > 0\) and every profile \(f\) supported in \(S\) meeting the mass, amplitude, and variation hypotheses, eventually along \(\mathcal{F}'\),
\begin{equation}\label{eq:density-lower}
  10^{-7}\Bigl(\sum_{x \in \Lambda} f_x^2\Bigr)^2
  \le p\,\bigl(D_\eta(Q_f) + \varepsilon\bigr).
\end{equation}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.10,0.95) rectangle (8.30,5.75);

  \draw[midgray,densely dotted,line width=0.65pt] (1.10,3.35) -- (8.30,3.35);

  \fill[hhbluefill!55] (1.25,3.35) -- (2.75,5.15) -- (4.25,3.35) -- cycle;
  \fill[hhvermfill!65] (4.85,3.35) -- (6.35,1.55) -- (7.85,3.35) -- cycle;

  \draw[hhplum,dash dot,line width=1.25pt]
    (1.25,3.400) -- (1.55,3.500) -- (1.85,3.650) -- (2.15,3.850) --
    (2.45,4.100) -- (2.75,4.400) -- (3.05,4.650) -- (3.35,4.850) --
    (3.65,5.000) -- (3.95,5.100) -- (4.25,5.150) -- (4.55,5.150) --
    (4.85,5.100) -- (5.15,5.000) -- (5.45,4.850) -- (5.75,4.650) --
    (6.05,4.400) -- (6.35,4.100) -- (6.65,3.850) -- (6.95,3.650) --
    (7.25,3.500) -- (7.55,3.400) -- (7.85,3.350) -- (8.15,3.350);

  \draw[hhblue,line width=1.30pt]
    (1.25,3.650) -- (1.55,3.950) -- (1.85,4.250) -- (2.15,4.550) --
    (2.45,4.850) -- (2.75,5.150) -- (3.05,4.850) -- (3.35,4.550) --
    (3.65,4.250) -- (3.95,3.950) -- (4.25,3.650) -- (4.55,3.350) --
    (4.85,3.050) -- (5.15,2.750) -- (5.45,2.450) -- (5.75,2.150) --
    (6.05,1.850) -- (6.35,1.550) -- (6.65,1.850) -- (6.95,2.150) --
    (7.25,2.450) -- (7.55,2.750) -- (7.85,3.050) -- (8.15,3.350);

  \foreach \kx/\ky in {1.25/3.650, 2.75/5.150, 4.55/3.350, 6.35/1.550, 8.15/3.350} {
    \fill[hhblue] (\kx,\ky) circle (1.9pt);
  }
  \foreach \kx/\ky in {4.25/5.150, 4.55/5.150} {
    \draw[hhplum,fill=white,line width=0.9pt] (\kx,\ky) circle (1.9pt);
  }

  \draw[hhblue,line width=1.30pt] (1.36,2.04) -- (1.92,2.04);
  \fill[hhblue] (1.64,2.04) circle (1.7pt);
  \node[anchor=west,font=\scriptsize] at (2.00,2.04) {Bipolar tent \(f(x_j)\)};

  \draw[hhplum,dash dot,line width=1.25pt] (1.36,1.54) -- (1.92,1.54);
  \draw[hhplum,fill=white,line width=0.85pt] (1.64,1.54) circle (1.7pt);
  \node[anchor=west,font=\scriptsize] at (2.00,1.54) {Primitive \(g(x_j)/R\)};

  \node[anchor=south,font=\scriptsize,text=hhblue] at (2.75,5.20) {\(+R\)};
  \node[anchor=west,font=\scriptsize,text=hhplum] at (4.76,5.20) {\(\max g = R^2\)};
  \node[anchor=north,font=\scriptsize,text=hhverm] at (6.35,1.48) {\(-R\)};

  \node[anchor=north west,font=\footnotesize\bfseries] at (1.18,5.66) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.10,0.95) rectangle (8.30,5.75);

\foreach \tx/\lbl in {1.25/{0}, 3.05/{R}, 4.85/{2R}, 6.65/{3R}} {
  \draw[black,line width=0.6pt] (\tx,0.95) -- (\tx,1.08);
  \draw[black,line width=0.6pt] (\tx,5.75) -- (\tx,5.62);
  \node[below=2pt,font=\scriptsize] at (\tx,0.95) {\(\lbl\)};
}
\draw[black,line width=0.6pt] (8.15,0.95) -- (8.15,1.08);
\draw[black,line width=0.6pt] (8.15,5.75) -- (8.15,5.62);
\node[below=2pt,font=\scriptsize] at (8.15,0.95) {\(4R{-}1\)};
\foreach \tx in {2.15, 3.95, 5.75, 7.55} {
  \draw[black,line width=0.45pt] (\tx,0.95) -- (\tx,1.02);
  \draw[black,line width=0.45pt] (\tx,5.75) -- (\tx,5.68);
}
\node[font=\footnotesize] at (4.70,0.22) {Longitudinal coordinate \(x_j\) (\(R = 6\))};

\foreach \ty/\lbl in {1.55/{-6}, 2.45/{-3}, 3.35/{0}, 4.25/{3}, 5.15/{6}} {
  \draw[black,line width=0.6pt] (1.10,\ty) -- (1.23,\ty);
  \draw[black,line width=0.6pt] (8.30,\ty) -- (8.17,\ty);
  \node[left=2pt,font=\scriptsize] at (1.10,\ty) {\(\lbl\)};
}
\foreach \ty in {1.10, 2.00, 2.90, 3.80, 4.70, 5.60} {
  \draw[black,line width=0.45pt] (1.10,\ty) -- (1.17,\ty);
  \draw[black,line width=0.45pt] (8.30,\ty) -- (8.23,\ty);
}
\node[rotate=90,font=\footnotesize] at (0.34,3.35) {Amplitude (\(f\) or \(g/R\))};

\node[anchor=north west,font=\footnotesize\bfseries] at (8.72,5.76) {(b)};

\begin{scope}[shift={(9.30,3.52)}]
  \fill[hhbluefill!75] (0.55,0.34) rectangle (2.15,1.58);
  \fill[hhvermfill!75] (2.15,0.34) rectangle (3.75,1.58);
  \draw[black,line width=0.75pt] (0.55,0.34) rectangle (3.75,1.58);
  \draw[subgray,densely dashed,line width=0.65pt] (2.15,0.34) -- (2.15,1.58);

  \node[font=\scriptsize,text=hhblue] at (1.35,0.96) {\(f > 0\)};
  \node[font=\scriptsize,text=hhverm] at (2.95,0.96) {\(f < 0\)};

  \draw[subgray,<->,line width=0.65pt] (0.55,0.10) -- (3.75,0.10);
  \node[below=1pt,font=\scriptsize,text=subgray] at (2.15,0.10) {\(4R\) (axis \(j\))};

  \draw[subgray,<->,line width=0.65pt] (0.28,0.34) -- (0.28,1.58);
  \node[left=1pt,font=\scriptsize,text=subgray,align=right] at (0.28,0.96) {\(W\)\\[-1pt]\(\ge R^3\)};

  \node[anchor=south,font=\scriptsize\bfseries,text=subgray] at (2.15,1.70)
    {Bipolar rod (\(V_\perp = W^{n - 1}\))};
\end{scope}

\begin{scope}[shift={(9.55,0.95)}]
  \draw[black,line width=0.7pt,->] (0,0) -- (3.60,0) node[right,font=\scriptsize] {\(p\)};
  \draw[black,line width=0.7pt,->] (0,0) -- (0,2.08) node[above,font=\scriptsize] {\(\eta\)};

  \draw[hhblue,line width=1.40pt,->] (0,1.76) -- (0,0.14);
  \node[anchor=west,font=\scriptsize,text=hhblue,align=left] at (0.18,1.60)
    {Optical (\(p = 0,\ \eta \downarrow 0\)):\\[-1pt]\(K_j(0, \ii\eta) \ge 10^{-8} m J\)};

  \draw[hhverm,dash dot,line width=1.20pt,->] (3.15,0.98) -- (3.15,0.08);
  \draw[hhverm,dash dot,line width=1.20pt,->] (3.06,0.00) -- (0.14,0.00);
  \node[anchor=north,font=\scriptsize,text=hhverm] at (1.68,-0.08)
    {Static: \(\eta \downarrow 0\), then \(p \to 0\)};

  \draw[hhplum,densely dotted,line width=0.90pt,->] (0.10,0.52) -- (3.02,0.52);
  \node[anchor=south,font=\scriptsize,text=hhplum] at (1.54,0.56)
    {\(K_j(0,\ii\eta) \le K_j(p e_i,\ii\eta)\)};

  \fill[black] (0,0) circle (2.2pt);
\end{scope}
\end{tikzpicture}
\caption{Bipolar rod test profile and convergence of the static transverse and optical limits. (a) Exact integer bipolar tent \(f(x_j)\) (solid blue, peaking at \(\pm R\) on disjoint supports of width \(2 R - 1\)) and its normalized longitudinal primitive \(g(x_j)/R\) (dash-dotted plum; the primitive \(g\) satisfies \(g(x_j) - g(x_j - 1) = f(x_j)\) and has maximum \(R^2\), so the plotted quantity \(g(x_j)/R\) has maximum \(R\)), shown for \(R = 6\). (b) Top: the \(n\)-dimensional bipolar rod \(f(x) = f(x_j)\prod_{k \ne j} \mathbf{1}_{0 \le x_k < W}\) with transverse width \(W = 2^{R^3} \ge R^3\) and cross-sectional volume \(V_\perp = W^{n - 1}\) (embedded in tori with \(4 R \le L\) and \(W \le L\)), whose normalized gradient overlaps converge to \(\delta_{kj}\delta_{lj}\) as \(R \to \infty\). Bottom: in the \((p, \eta)\) plane, the Matsubara minimum \(K_j(0, \ii\eta) \le K_j(p e_i, \ii\eta)\) together with the \(\eta\)-uniform optical bound \(K_j(0, \ii\eta) \ge 10^{-8} m J\) forces the static transverse limit (\(\eta \downarrow 0\) then \(p \to 0\)) to coincide with the optical limit (\(p = 0\) then \(\eta \downarrow 0\)).}
\label{fig:rod}
\end{figure}

We apply~\eqref{eq:density-lower} to an explicit bipolar rectangular rod profile along axis \(j\) (Figure~\ref{fig:rod}). Fix an integer longitudinal scale \(R \ge 1\) and dyadic transverse width \(W = 2^k \ge R^3\) (with cross-sectional volume \(V_\perp = W^{n - 1}\)); in the finite-volume estimates below we assume the torus fits the rod, namely
\begin{equation}\label{eq:wide-box}
  1 \le R, \qquad 4 R \le L, \qquad R^3 \le W \le L,
\end{equation}
which holds eventually along \(\mathcal{F}'\) for every fixed \(R\) and \(W = 2^{R^3}\). Let \(\mathrm{tent}_R(x_j) = \sum_{l = 0}^{R - 1} \mathbf{1}_{0 \le (x_j - l) < R}\) be the discrete triangular pulse of height \(R\) and sum \(R^2\), define the zero-sum bipolar longitudinal profile
\begin{equation}\label{eq:bipolar}
  f_{\mathrm{long}}(x_j) = \mathrm{tent}_R(x_j) - \mathrm{tent}_R(x_j - 2 R),
\end{equation}
and extend it across a transverse block of side \(W\) by \(f_{R, W}(x) = f_{\mathrm{long}}(x_j)\prod_{l \ne j} \mathbf{1}_{0 \le x_l < W}\). Under~\eqref{eq:wide-box}, we have \(\sum_x \abs{f_{R, W}(x)} = 2 R^2 V_\perp\), \(\sum_x f_{R, W}(x)^2 \ge R^3 V_\perp\), and the explicit longitudinal primitive \(g(x_j) = \sum_{l = 0}^{2 R - 1} \mathrm{tent}_R(x_j - l)\) satisfies \(g(x_j) - g(x_j - 1) = f_{\mathrm{long}}(x_j)\) and \(\sum_{x_j} g(x_j)^2 \le 4 R^5\). We bound the Dirichlet energy directly without any continuum Green-function estimate by multiplying the lattice Poisson equation \(\mathcal{L}\phi = f_{R, W}\) by \(\phi\), summing by parts against \(f_{\mathrm{long}}(x_j) = g(x_j) - g(x_j - 1)\), and applying Cauchy--Schwarz between \(g\) and \(\nabla_j \phi\):
\begin{equation}\label{eq:rod-dirichlet}
  \mathcal{D}(\phi) \le 4 R^5 V_\perp.
\end{equation}
To control the equal-time diagonal subtraction in the two-time infrared form without a factor growing faster than \(V_\perp\), we restrict the time kernel to a single time window and apply \(k\) successive spatial reflections (doublings) along each of the \(n - 1\) transverse axes to build width \(W = 2^k\), proving the one-sided lower bound \(D_{ii} \ge -4 \times 10^{75} R^4 V_\perp\) (linear in \(V_\perp\)). Averaging over time-window rows yields an infrared bound \(p \le 2 R^5 V_\perp / (m J)\) (using \(m J \le 32 \times 10^{-100}\)). Substituting into~\eqref{eq:density-lower} with \(\varepsilon = 10^{-8} m J R V_\perp\) gives, for every fixed \(\eta > 0\) and every sufficiently large fixed \(R\) (with \(W = 2^{R^3}\)), eventually along the refined filter \(\mathcal{F}'\) (where cutoff removal is already built into the finite-box states),
\begin{equation}\label{eq:rod-lower}
  \frac{D_\eta(Q_{f_{R, W}})}{4 R V_\perp} \ge 10^{-8} m J.
\end{equation}

Finally, pass to the refined joint local limit \(\mathcal{F}'\) first at each fixed \(R\), and then let \(R \to \infty\). Under~\eqref{eq:wide-box}, for any displacement \(z \in \Z^n\), the normalized gradient overlap
\begin{equation}\label{eq:grad-overlap}
  B_{kl}(z) = \frac{1}{4 R V_\perp} \sum_{x \in \Lambda} (\nabla_k f_{R, W})(x + z)\,(\nabla_l f_{R, W})(x)
\end{equation}
satisfies \(\abs{B_{kl}(z)} \le 2/R\) whenever \(k \ne j\) or \(l \ne j\) (because \(W \ge R^3\) suppresses the transverse boundary faces), \(B_{jj}(0) = 1\), and \(\abs{B_{jj}(z + e_r) - B_{jj}(z)} \le 2/R\), so \(B_{kl}(z) \to \delta_{kj}\delta_{lj}\) pointwise for every fixed \(z \in \Z^n\) with uniform bound \(\abs{B_{kl}(z)} \le 2\). By dominated convergence against the summable damped current envelope~\eqref{eq:damped-lr} at fixed \(\eta > 0\), dividing the Ward identity~\eqref{eq:ward-finite} by \(4 R V_\perp\) converges to \(K_j(0, \ii\eta)\) of the original stress/current limit \((T, L)\). Equation~\eqref{eq:rod-lower} therefore proves \(K_j(0, \ii\eta) \ge 10^{-8} m J\) for every \(\eta > 0\), which together with~\eqref{eq:matsubara-min} establishes~\eqref{eq:cold-floor} and~\eqref{eq:cold-equal} and completes Theorem~\ref{thm:cold}.

%% file: gaps.tex
\section{Uniform Excitation Gaps}\label{sec:gaps}

Theorem~\ref{thm:gaps} operates on the \(O(1)\) local pairing scale rather than the \(O(t^2)\) coherent transfer scale and requires neither the virtual integrals \(C_\mp\) nor a thermodynamic limit (in contrast to purely fermionic attractive Hubbard gap bounds~\cite{tian1997,gky2026}, the present argument handles full dynamical phonons and on-site Hubbard repulsion \(U = 1\) uniformly in box volume). On every finite periodic box \(\Lambda\) at zero external field (\(A = 0\)), let \(T = \max_i \sum_{e \ni i} \abs{t w_e}\) be the maximum absolute row sum of hopping amplitudes incident on a site. Since each site has at most \(256\) incident edges, each with \(\abs{w_e} \le 4\), we have \(0 \le T \le 1024 t\) and \(\sigma = 1/2 - 16 T \ge 0.49\) for all \(0 < t \le 10^{-50}\).

\subsection{Signed-spin Euler expansion}\label{subsec:gaps-euler}

In the displaced basis~\eqref{eq:site-ham}, every singly occupied site pays an atomic energy penalty at least \(1/2\), regardless of its oscillator level. For any finite cutoff \(K\), write \(H_K = H_0 + V_K\) where \(H_0 = \sum_i h_i \ge 0\) is diagonal in the displaced occupation--phonon basis and \(V_K\) is the real symmetric hopping perturbation. Mark each basis state \(x \in \mathcal{H}_K\) by the signed spin labels on its singly occupied sites, whose sum equals the total electronic spin imbalance
\begin{equation}\label{eq:spin-imbalance}
  q(x) = N_\uparrow(x) - N_\downarrow(x)
\end{equation}
(doubly occupied and empty sites carry zero net spin). Given any lower bound \(\epsilon\) on \(H_K\) (in particular \(\epsilon = E_{0, K}\)) and a basis state \(x\) with signed imbalance \(q = q(x)\), consider the shifted Euler operator \(A_\tau = I - \tau(H_K - \epsilon I)\) with step \(\tau > 0\) chosen so that
\begin{equation}\label{eq:euler-step}
  \tau\bigl(\sigma\abs{q} + 8 T N_{\mathrm{spin}} + \norm{H_K - \epsilon I}\bigr) \le 1,
\end{equation}
where \(N_{\mathrm{spin}} = 2 m V\) is the total number of electronic spin-orbitals.

When a single hopping edge \(e = (i, j)\) acts on a basis state and creates or alters a singly occupied site, exact particle-number and spin conservation leave two local possibilities: either a single-occupancy spin label migrates across the edge, or a hop breaks a doubly occupied/empty pair into two opposite-spin single occupancies at \(i\) and \(j\) (or performs the reverse recombination process), whose signed polarities cancel in \(q(x)\). To exploit this structure without expanding spectator sites or excluding neutral virtual pair-breaking states (\(q(x) = 0\)), we introduce partial signed single-occupancy markings on powers \(A_\tau^k\) and refine only across slices where the marked set mismatches. Controlling the row norms of the resulting marked transition slices by \(T\) yields the uniform power bound
\begin{equation}\label{eq:euler-power}
  \norm{|x\rangle\langle x|\,A_\tau^k} \le (1 - \tau\sigma\abs{q(x)})^k
  \qquad (\forall k \in \Nat).
\end{equation}
If \(\psi\) is any eigenvector of \(H_K\) with eigenvalue \(y\) and nonzero amplitude \(\psi(x) \ne 0\), then \(A_\tau^k \psi = (1 - \tau(y - \epsilon))^k \psi\); taking \(k \to \infty\) in~\eqref{eq:euler-power} forces \(y \ge \epsilon + \sigma\abs{q(x)}\) (and in particular \(y \ge E_{0, K} + \sigma\abs{q(x)}\)).

\begin{proposition}[Finite-section sector lower bounds]\label{prop:gap-finite}
For every finite cutoff \(K \in \Nat\) and every vector \(v \in \mathcal{H}_K\), let \(E_{0, K} = \inf_{\norm{w} = 1} \langle w, H_K w \rangle\). Then:
\begin{enumerate}
  \item If \(v\) is supported on basis states of fixed spin imbalance \(q = N_\uparrow - N_\downarrow\), then \(\langle v, H_K v \rangle \ge (E_{0, K} + \sigma \abs{q})\norm{v}^2\).
  \item If \(v\) is supported on states of odd total electron number, then \(\langle v, H_K v \rangle \ge (E_{0, K} + \sigma)\norm{v}^2\).
  \item If \(v\) is supported on states of even total electron number and is orthogonal to every spin singlet (\(S_K^+ w = S_K^- w = 0\)), then \(\langle v, H_K v \rangle \ge (E_{0, K} + 2\sigma)\norm{v}^2\).
\end{enumerate}
\end{proposition}

\begin{proof}[Sketch of proof]
Every basis state \(x\) in the sector of fixed spin imbalance \(q\) has \(\abs{q(x)} = \abs{q}\), and every basis state \(x\) of odd total electron number \(N_\uparrow(x) + N_\downarrow(x)\) has odd \(q(x) = N_\uparrow(x) - N_\downarrow(x)\) and hence \(\abs{q(x)} \ge 1\). The signed-spin Euler exclusion \(y \ge E_{0, K} + \sigma\abs{q(x)}\) therefore implies~(1) and~(2) on every eigenstate with support in those sectors, and Rayleigh-quotient decomposition extends the bound to arbitrary trial vectors. For~(3), note that the two spin channels share identical displaced hopping amplitudes (including on the intracell triangles), so both electronic spin ladder operators \(S_K^+\) and \(S_K^-\) commute with \(H_K\) and shift \(q\) by \(\pm 2\) while preserving even electron parity. Given an even-electron eigenstate \(v\) of \(H_K\) orthogonal to all spin singlets, either \(v\) has nonzero projection onto a sector with \(\abs{q} \ge 2\) (immediately paying at least \(2\sigma\) by~(1)), or \(v\) lies in \(q = 0\) with \(S_K^+ v \ne 0\) or \(S_K^- v \ne 0\). In the latter case, \(S_K^\pm v\) is a nonzero eigenstate of \(H_K\) with the \emph{same} eigenvalue and spin imbalance \(q = \pm 2\), so~(1) again forces its energy to be at least \(E_{0, K} + 2\sigma\).
\end{proof}

\subsection{Singlet ground state in the full Fock space}\label{subsec:gaps-attain}

Because the finite-section Hamiltonians \(H_K\) are nested compressions, the lowest energies \(E_{0, K}\) decrease monotonically with \(K\). On the other hand, the cutoff-uniform heat-trace majorant~\eqref{eq:trace-majorant} bounds \(E_{0, K}\) uniformly from below (via \(\ee^{-\beta E_{0, K}} \le Z_K(\beta, 0)\)), so \(y = \lim_{K \to \infty} E_{0, K}\) exists as a finite real number and coincides with the variational infimum \(\inf \mathcal{E}(\text{all})\) over arbitrary sequences of finite-support complex trials of asymptotic unit norm. Passing Proposition~\ref{prop:gap-finite} through such sequences establishes~\eqref{eq:gap-q}, \eqref{eq:gap-odd}, and~\eqref{eq:gap-spin}, and shows that the infimum is already achieved in the neutral sector \(q = 0\) (and in fact by spin singlets).

To prove that \(y\) is attained by a normalized vector \(\psi \in \ell^2(\Omega)\) in the full countable Fock space with vanishing Galerkin residual, choose for each \(K\) a unit-norm lowest-energy eigenvector \(v_K \in \mathcal{H}_K\) of \(H_K\). By Proposition~\ref{prop:gap-finite}(2)--(3) and \(\sigma \ge 0.49 > 0\), every \(v_K\) is automatically an even-electron spin singlet. Extending \(v_K\) by zero to \(\Omega\), diagonal compactness extracts a pointwise convergent limit \(\psi \in \ell^2(\Omega)\) along an ultrafilter extending \(K \to \infty\). Any configuration outside the first \(k + 1\) oscillator levels has at least one site with phonon number \(\ge k + 1\) and hence atomic energy at least \(\omega(k + 1)\); since \(H_K = H_0 + V_K\) with \(\norm{V_K}\) uniformly bounded by the finite-box kinetic bound, the total squared weight of \(v_K\) outside \(\mathcal{H}_k\) decays uniformly as \(O((\omega(k + 1))^{-1})\). This oscillator trapping bound prevents norm escape to infinity, giving \(\sum_{x \in \Omega} \psi(x)^2 = 1\). Because the spin-ladder operators act strictly within the electronic factor and leave phonon levels untouched, every finite-section restriction \(\psi_K\) inherits the singlet equations \(S_K^\pm \psi_K = 0\). Finally, we bound the projected eigenvalue residual \(\norm{H_K \psi_K - y\,\psi_K}_2^2\) by the omitted tail mass \(1 - \norm{\psi_K}_2^2\) times the squared finite-box kinetic norm. This yields \(\lim_{K \to \infty} \norm{H_K \psi_K - y\,\psi_K}_2^2 = 0\) and completes Theorem~\ref{thm:gaps}.

%% file: discussion.tex
\section{Discussion}\label{sec:discussion}

\subsection{Separation of energy scales}\label{subsec:disc-scales}

The four models in Table~\ref{tab:models} exhibit a sharp separation between two microscopic energy scales within a single half-filled repulsive Hubbard--Holstein Hamiltonian. On the \(O(1)\) scale, binding two electrons into an on-site bipolaron via \(U_{\mathrm{eff}} = U - 2 g^2/\omega = -1\) opens a uniform single-electron gap \(\sigma = 1/2 - 16 T \ge 0.49\) and an even-sector non-singlet spin gap \(2\sigma \ge 0.98\) on every finite box (Theorem~\ref{thm:gaps}). Crucially, the gap proof is independent of the phonon frequency \(\omega \ge 1\) and of the virtual pair-transfer integrals \(C_\mp\): breaking a local singlet pair costs \(O(1)\) energy regardless of how strongly retarded the phonons are.

By contrast, coherent pair motion and phase rigidity live on the second-order virtual scale \(J = C_-(\omega, r)\, t^2\), where retardation enters dramatically. At \(\omega = 1024\), the displacement \(r = 1/32\) is small, so \(C_- > 0.996\) and the diagonal repulsion exceeds pair transfer by less than \(1\%\) (\(\Delta < 1.01\)); a minimal three-site triangular cell (\(m = 3, \gamma = 31/10\) in 3D) or four-site tetrahedron (\(m = 4, \gamma = 4\) in 2D) suffices to frustrate charge ordering and enforce macroscopic transverse pair order. At unit frequency \(\omega = g = 1\), the Franck--Condon factor suppresses both the single-site electronic pair amplitude (\(\ee^{-2 r^2} = \ee^{-2}\)) and the two-point pair correlation and condensate density (\(\ee^{-4 r^2} = \ee^{-4}\)). At the same time, virtual pair transfer drops to \(C_- = \frac{1}{2}\ee^{-2}(1 - \ee^{-2}) \approx 0.0585\), while diagonal charge repulsion outweighs pair transfer by a factor \(\Delta = \ee^2 \approx 7.389\). Increasing the cell size to \(m = 32\) strengthens the geometric frustration of intracell charge configurations in~\eqref{eq:cell-moment} enough to keep \(X_*/U_* \ge 0.3801\), preserving positive-temperature condensation and stiffness in 3D and zero-temperature ODLRO and transverse stiffness in both 2D and 3D even under strong phonon retardation.

Heuristically, this separation of scales parallels the preformed-pair (pseudogap) picture expected in strongly coupled electron--phonon superconductors~\cite{han2020}, where phase coherence is anticipated at temperatures on the virtual pair-transfer scale \(T_c \sim J\) well below the local pair-binding scale \(\sim 1/2\). Strictly speaking, Theorems~\ref{thm:warm} and~\ref{thm:gaps} establish one-sided sufficient conditions (\(\beta J \ge 100\) for positive-temperature order in 3D and zero-temperature variational gaps on every finite box) rather than upper bounds on \(T_c\) or finite-temperature spectral gaps; they rigorously secure the superconducting and ground-sector pairing sides of this hierarchy from first principles without replacing dynamical phonons by an instantaneous attractive Hubbard interaction.

\subsection{Order parameter versus phase rigidity}\label{subsec:disc-rigidity}

A central lesson of the proof is that superconducting ODLRO and superfluid stiffness impose genuinely distinct mathematical demands on the microscopic state. At positive temperature in 3D, a macroscopic uniform electronic pair mode \(\langle P^\dagger P \rangle \ge \rho_{\min}\) follows from combining the two-time infrared bound with local Schrieffer--Wolff moments, yet does not by itself rule out soft long-wavelength phase twists. Controlling the seam-twist stiffness \(\Upsilon_L \ge 10^{-34} m J\) required tracking pair charge transported across two parallel reflection cuts and proving a finite-angle partition-function defect at scale \(\theta_0 = O((m \beta J L)^{-1/2})\), followed by arithmetic reflection transfer to single-axis static transverse profiles.

At zero temperature in 2D and 3D, pointwise ODLRO \(\lim_{z\to\infty} \langle d_{0a}^\dagger d_{zb} \rangle \ge 0.006\,\ee^{-4 r^2}\) survives along every joint local limit without imposing any ratio between \(L\) and \(\beta\), and provides the essential input for constructing the slowly varying Gaussian-filtered skew pair probe in the Ward identity. Combined with the Matsubara reflection minimum \(K_j(0, \ii\eta) \le K_j(p e_i, \ii\eta)\), Theorem~\ref{thm:cold}(3) establishes not only a uniform lower bound \(10^{-8} m J\) on the static transverse response, but also exact equality between the two ordered limits distinguished by Scalapino, White, and Zhang~\cite{swz1993}: the static transverse stiffness (\(\eta \downarrow 0\) before \(p \to 0\)) and the optical weight (\(p = 0\) before \(\eta \downarrow 0\)).

\subsection{Open problems}\label{subsec:disc-open}

Several sharp mathematical and physical questions remain open beyond Theorems~\ref{thm:setup}--\ref{thm:gaps}:
\begin{enumerate}
  \item \emph{Canonical ensembles.} All thermal statements are proved in the grand-canonical ensemble at \(\mu = 0\) (where exact half filling \(\langle Q_{\mathrm{tot}} \rangle = 0\) is verified). Extending electronic pair condensation and stiffness to the canonical ensemble at strictly fixed electron number \(N = m V\), or bounding the zero-temperature ground-state boundary-twist curvature directly on finite boxes, remains open.
  \item \emph{Two dimensions at positive temperature.} In two dimensions, continuous \(U(1)\) charge symmetry (which commutes with the local electron--phonon coupling) is expected by Hohenberg--Koma--Tasaki arguments~\cite{hohenberg1967,komatasaki1992} to preclude ODLRO at any positive temperature, and Theorem~\ref{thm:cold} applies to joint zero-temperature limits. Proving a positive-temperature Berezinskii--Kosterlitz--Thouless phase with algebraic pair-correlation decay and positive helicity modulus in the 2D finite-frequency Hubbard--Holstein model is a major open target.
  \item \emph{Single-orbital lattices and moderate hopping.} Our sufficient thresholds \(t \le 10^{-50}\), \(\xi \le 10^{-16}\), and cell sizes \(m \in \{3, 4, 32\}\) make all error estimates simultaneous and provide no estimate of critical hopping strengths or optimal cell sizes. Establishing rigorously phonon-mediated superconductivity on a single-orbital frustrated lattice (such as the triangular lattice studied numerically in~\cite{li2019}) or at \(O(1)\) hopping remains open.
  \item \emph{Spectral gaps and dynamical gauge fields.} Theorem~\ref{thm:gaps} proves ground-sector variational gaps at zero external field and makes no claim about hard gaps in finite-temperature spectral functions. Likewise, the Peierls field \(A\) is external; coupling to a dynamical electromagnetic field (Meissner screening and the Anderson--Higgs mechanism) lies outside the present Hamiltonian.
\end{enumerate}

%% file: verification.tex
\section{Formal Verification}\label{app:verification}

\subsection{Theorem concordance}\label{subsec:app-lean}

Every main theorem and proof construction in Sections~\ref{sec:model}--\ref{sec:gaps} corresponds directly to formally verified declarations in Lean~4.36.0 using Mathlib~\cite{lean4,mathlib}, packaged in the standalone Apache-2.0 repository \url{https://github.com/takkyu2/holstein-mirror-lean} (commit \code{270c047}; Zenodo archive \url{https://doi.org/10.5281/zenodo.25695996}). The repository contains \(571\) Lean \code{module} files totaling \(48{,}005\) physical lines: an independent specification \code{Challenge.lean} (\(556\) lines, \(27{,}419\) bytes, importing \(11\) pinned Mathlib submodules and containing one intentional \code{sorry} slot on \code{Mirror.mirror_lattice}), a public proof entry point \code{Solution.lean} importing \code{Mirror.Examples} (never importing \code{Challenge.lean}), \(432\) domain modules under \code{Mirror/}, \(136\) reusable linear-algebra, CAR, reflection, and flow helpers under \code{Plaquette/}, and the axiom checkpoint file \code{Axioms.lean}. All \(569\) modules in the import closure of \code{Solution.lean} contain zero \code{sorry} placeholders, zero \code{native_decide} calls, zero custom axioms, and zero compiler warnings. The definition prefix of \code{Mirror/Specification.lean} matches \code{Challenge.lean} byte for byte. Table~\ref{tab:concordance} maps every theorem and proof stage in this paper to the corresponding Lean declarations and modules.

\begin{table}[!b]
\centering
\caption{Concordance between results in this paper and the standalone Lean~4.36.0 formalization \code{holstein-mirror-lean}. In \code{Challenge.lean}, all four main theorems are assembled into the single comparison target \code{Mirror.mirror_lattice}.}
\label{tab:concordance}
\scriptsize
\renewcommand{\arraystretch}{1.04}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.24\textwidth}>{\raggedright\arraybackslash}p{0.30\textwidth}>{\raggedright\arraybackslash}p{0.40\textwidth}@{}}
\toprule
Paper result / section & Specification in \code{Challenge.lean} & Primary proof modules (\code{Mirror/}, \code{Plaquette/}) \\
\midrule
Theorem~\ref{thm:setup}(1) (oscillators, CAR) & \code{Atomic}, \code{Oscillators}, \code{CAR} & \code{Mirror/MatchAtoms.lean}, \code{Oscillator.lean}, \code{Propagation.lean}, \code{Coefficients.lean}, \code{Plaquette/CAR.lean} \\
Theorem~\ref{thm:setup}(2) (reflection geometry) & \code{Geometry}, \code{inside}, \code{link}, \code{faceSign} & \code{Mirror/MatchFace.lean}, \code{Geometry.lean}, \code{Reflect.lean}, \code{Arcs.lean}, \code{Beam.lean} \\
Theorem~\ref{thm:setup}(3) (Fock-space Gibbs, half filling) & \code{HeatLaw}, \code{Gibbs}, \code{part}, \code{free} & \code{Mirror/MatchTrace.lean}, \code{MatchHeat.lean}, \code{Glide.lean}, \code{FockTheory.lean}, \code{Partition.lean}, \code{Normal.lean} \\
Theorem~\ref{thm:setup}(4) (Peierls derivatives, unitary group, holonomy) & \code{Normalization}, \code{Dynamics}, \code{GroupLaw}, \code{FullLaw} & \code{Mirror/CurrentUnits.lean}, \code{MatchTime.lean}, \code{MatchGroup.lean}, \code{MatchFull.lean}, \code{Unitary.lean}, \code{KernelTrace.lean} \\
Section~\ref{sec:condensate} (two-time IR, SW rotation, 3D ODLRO) & \code{Warm} (first conjunct), \code{cutDensity} & \code{Mirror/Windows.lean}, \code{Cold.lean}, \code{Discard.lean}, \code{Exchange.lean}, \code{Score.lean}, \code{Rows.lean}, \code{Green.lean}, \code{Cubic.lean}, \code{CutOrder.lean} \\
Theorem~\ref{thm:warm} and Section~\ref{sec:stiffness} (3D \(T > 0\) stiffness) & \code{Warm}, \code{winding}, \code{curvature}, \code{seam}, \code{axis} & \code{Mirror/WarmCase.lean}, \code{Thermal.lean}, \code{Plates.lean}, \code{Defect.lean}, \code{Witness.lean}, \code{Arithmetic.lean}, \code{Force.lean}, \code{Stiffness.lean} \\
Theorem~\ref{thm:cold}(1)--(2) (2D/3D \(T = 0\) ODLRO) & \code{Joint}, \code{PairLimit}, \code{Cold} (first two conjuncts) & \code{Mirror/Planar.lean}, \code{Each.lean}, \code{Signal.lean}, \code{Lists.lean}, \code{PointOrder.lean}, \code{MatchStatic.lean} \\
Theorem~\ref{thm:cold}(3) (Ward bound, static = optical) & \code{Samples}, \code{StaticLaw}, \code{kernel}, \code{static} & \code{Mirror/Lieb.lean}, \code{H33.lean}, \code{Peak.lean}, \code{StaticLimit.lean}, \code{WardFinite.lean}, \code{DensityLower.lean}, \code{RodPotential.lean}, \code{TrialLower.lean}, \code{Optical.lean}, \code{H3.lean} \\
Theorem~\ref{thm:gaps} and Section~\ref{sec:gaps} (spin/odd gaps, singlet) & \code{Energies}, \code{Attained}, \code{Gap}, \code{Singlet}, \code{SpinSpace} & \code{Mirror/Strand.lean}, \code{Powers.lean}, \code{SpinSubspace.lean}, \code{CoreGap.lean}, \code{Gap.lean}, \code{Trapping.lean}, \code{Attain.lean}, \code{MatchGap.lean} \\
Unified 4-model target & \code{Crystal}, \code{Mirror.mirror_lattice} & \code{Mirror/Examples.lean}, \code{Solution.lean} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Kernel verification}\label{subsec:app-verify}

On December~27, 2026 on an x86-64 Linux host (Ubuntu~24.04, Python~3.12.3), a single clean verification pass (\code{VERIFY_JOBS=4 scripts/verify.sh}, one thread per Lean worker) compiled the isolated \code{Challenge.lean} module under a canonical Palomar alias, built all \(569\) proof-closure modules with zero warnings, ran \texttt{\#print axioms} on all \(4{,}774\) named declarations in the proof closure (confirming that \code{Mirror.mirror_lattice} depends exclusively on \code{propext}, \code{Classical.choice}, and \code{Quot.sound}), and immediately executed \code{scripts/compare.sh} inside \code{bubblewrap}. Both \code{con-ron --jobs=2 --verified} (accepting \(62{,}532\) exported declarations) and Lean's default kernel independently accepted the identical exported \code{Solution} artifact, terminating with \code{Your solution is okay!}. Subsequent standalone packaging removed draft paper build files, performed seventeen strictly comment-only cleanups across seventeen files in \code{Mirror/} and \code{Plaquette/} (leaving \(100\%\) of non-comment Lean code and exact physical line counts byte-for-byte identical across all \(571\) Lean files, as attested by the invariant code-only SHA-256 digest in Table~\ref{tab:verify}), and added English documentation and Palomar v0.4 metadata, with the standalone repository structure and file manifests verified offline by \code{scripts/check.py --manifest}. Table~\ref{tab:verify} summarizes the recorded metrics and SHA-256 digests.

\begin{table}[!b]
\centering
\caption{Verification metrics and SHA-256 fingerprints recorded for \code{holstein-mirror-lean}.}
\label{tab:verify}
\scriptsize
\renewcommand{\arraystretch}{1.00}
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}ll@{}}
\toprule
Quantity & Recorded value \\
\midrule
Lean toolchain & \code{leanprover/lean4:v4.36.0} (\code{611c117bfaf7b7ae...}) \\
Mathlib pin & \code{v4.36.0} (\code{fc4f59e577feb1a4...}, \(9\) pinned packages, \(62\) direct imports) \\
Standalone checkout size & \(606\) files, \(2{,}572{,}406\) bytes (\(2.45\) MiB; limit \(500\) MiB) \\
Lean source inventory & \(571\) \code{module} files, \(48{,}005\) lines; \code{Challenge.lean} \(556\) lines / \(27{,}419\) bytes \\
Build + 4,774-declaration axiom audit & \(228.84\) s wall, max process RSS \(1.82\) GiB, exit \(0\) \\
Export + dual-kernel comparison & \(151.88\) s wall (\code{con-ron} + Lean default: \(123.99\) s, \(62{,}532\) decls), exit \(0\) \\
Total single-pass wall time & \(380.75\) s, max process RSS \(3.75\) GiB \\
Code-only Lean SHA-256 (571 files, invariant) & \code{cb7b760cda771c2dca56a8383d0a4e48e7326c6125832d25e40831691ba70147} \\
Standalone \code{lean-sha256} (571 files) & \code{9587d968217a6eb6b3393921b3e17a50788538f175ede309702fea5e7f1a9dba} \\
Standalone \code{inputs-sha256} (586 inputs) & \code{54aa5e4a7cb9b1baf9d83604c04cb7018f4bcba3c085632193bc5b2a954bf98b} \\
Pre-packaging Linux VM inputs SHA-256 & \code{d5f1e3275e8da671aa4c1f40ed1d36c8258699c5e023bbe6cfec558d2b517685} \\
Apache-2.0 \code{LICENSE} SHA-256 & \code{cfc7749b96f63bd31c3c42b5c471bf756814053e847c10f3eb003417bc523d30} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Finite-volume diagnostics}\label{subsec:app-checks}

Five deterministic Python programs in \code{checks/} (using no random seeds and supplying no premise to Lean) independently check the model conventions and finite-volume identities:
{\small\begin{itemize}\setlength{\itemsep}{1.5pt}\setlength{\parskip}{0pt}
  \item \code{checks/cuts.py} and \code{checks/lattice.py}: reconstruct relative mirror signs from raw adjacency tables on periods \(L \in \{6, 10, 14\}\), verify every \(\pi\)-flux plaquette, particle--hole glide, and winding gauge, compute exact rational pivots of the channel matrix \(1 + \xi\delta_{ab}\) at \(\xi = 10^{-16}\), and enclose \(C_-, C_+, \Delta\) to width \(< 10^{-35}\).
  \item \code{checks/bond.py}: diagonalizes an isolated two-site bond in the one-up, one-down sector to \(175\) decimal digits at \(t = 10^{-50}\), matching \((E_1 - E_0)/(4 t^2)\) and \(-(E_1 + E_0)/(4 t^2)\) against finite virtual sums to \(2 \times 10^{-72}\) and quantifying the truncation error of low cutoffs (still \(1.4 \times 10^{-4}\) and \(1.0 \times 10^{-3}\) at \(\omega = 1, K = 4\)).
  \item \code{checks/spectrum.py}: verifies Peierls derivatives against charge commutators, undressed pair-operator compression without extra intermediate projection, real-time commutator integration via a Sylvester equation, the Ward identity~\eqref{eq:ward-finite} at three imaginary frequencies \(\ii\eta\), and agreement of zero-magnetization even non-singlet and nonzero even-magnetization lower edges on a signed triangle.
  \item \code{checks/rod.py}: solves the discrete periodic Poisson equation on 2D and 3D tori via FFTs, verifies~\eqref{eq:rod-dirichlet}, and checks exact integer gradient overlaps \(B_{kl}(z)\) up to \(R = 1024\) with \(W \ge R^3\).
\end{itemize}}

%% file: main.bbl
\begin{thebibliography}{99}

\bibitem{holstein1959a}
T.~Holstein,
\emph{Studies of polaron motion: Part I. The molecular-crystal model},
Ann. Phys. \textbf{8} (1959), 325--342.
\url{https://doi.org/10.1016/0003-4916(59)90002-8}

\bibitem{holstein1959b}
T.~Holstein,
\emph{Studies of polaron motion: Part II. The ``small'' polaron},
Ann. Phys. \textbf{8} (1959), 343--389.
\url{https://doi.org/10.1016/0003-4916(59)90003-X}

\bibitem{hubbard1963}
J.~Hubbard,
\emph{Electron correlations in narrow energy bands},
Proc. R. Soc. Lond. A \textbf{276} (1963), 238--257.
\url{https://doi.org/10.1098/rspa.1963.0204}

\bibitem{langfirsov1963}
I.~G.~Lang and Yu.~A.~Firsov,
\emph{Kinetic theory of semiconductors with low mobility},
Sov. Phys. JETP \textbf{16} (1963), 1301--1312
(Zh. Eksp. Teor. Fiz. \textbf{43} (1962), 1843--1860).

\bibitem{freericks1993}
J.~K.~Freericks,
\emph{Strong-coupling expansions for the attractive Holstein and Hubbard models},
Phys. Rev. B \textbf{48} (1993), 3881--3891.
\url{https://doi.org/10.1103/PhysRevB.48.3881}

\bibitem{han2020}
Z.~Han, S.~A.~Kivelson, and H.~Yao,
\emph{Strong coupling limit of the Holstein--Hubbard model},
Phys. Rev. Lett. \textbf{125} (2020), 167001.
\url{https://doi.org/10.1103/PhysRevLett.125.167001}

\bibitem{noack1991}
R.~M.~Noack, D.~J.~Scalapino, and R.~T.~Scalettar,
\emph{Charge-density-wave and pairing susceptibilities in a two-dimensional electron-phonon model},
Phys. Rev. Lett. \textbf{66} (1991), 778--781.
\url{https://doi.org/10.1103/PhysRevLett.66.778}

\bibitem{berger1995}
E.~Berger, P.~Val\'a\v{s}ek, and W.~von~der~Linden,
\emph{Two-dimensional Hubbard--Holstein model},
Phys. Rev. B \textbf{52} (1995), 4806--4814.
\url{https://doi.org/10.1103/PhysRevB.52.4806}

\bibitem{costa2018}
N.~C.~Costa, T.~Blommel, W.-T.~Chiu, G.~Batrouni, and R.~T.~Scalettar,
\emph{Phonon dispersion and the competition between pairing and charge order},
Phys. Rev. Lett. \textbf{120} (2018), 187003.
\url{https://doi.org/10.1103/PhysRevLett.120.187003}

\bibitem{yang1989}
C.~N.~Yang,
\emph{\(\eta\) pairing and off-diagonal long-range order in a Hubbard model},
Phys. Rev. Lett. \textbf{63} (1989), 2144--2147.
\url{https://doi.org/10.1103/PhysRevLett.63.2144}

\bibitem{zhang1990}
S.~Zhang,
\emph{Pseudospin symmetry and new collective modes of the Hubbard model},
Phys. Rev. Lett. \textbf{65} (1990), 120--122.
\url{https://doi.org/10.1103/PhysRevLett.65.120}

\bibitem{yang1962}
C.~N.~Yang,
\emph{Concept of off-diagonal long-range order and the quantum phases of liquid He and of superconductors},
Rev. Mod. Phys. \textbf{34} (1962), 694--704.
\url{https://doi.org/10.1103/RevModPhys.34.694}

\bibitem{fbj1973}
M.~E.~Fisher, M.~N.~Barber, and D.~Jasnow,
\emph{Helicity modulus, superfluidity, and scaling in isotropic systems},
Phys. Rev. A \textbf{8} (1973), 1111--1124.
\url{https://doi.org/10.1103/PhysRevA.8.1111}

\bibitem{swz1993}
D.~J.~Scalapino, S.~R.~White, and S.~Zhang,
\emph{Insulator, metal, or superconductor: The criteria},
Phys. Rev. B \textbf{47} (1993), 7995--8007.
\url{https://doi.org/10.1103/PhysRevB.47.7995}

\bibitem{lieb1989}
E.~H.~Lieb,
\emph{Two theorems on the Hubbard model},
Phys. Rev. Lett. \textbf{62} (1989), 1201--1204;
Erratum: Phys. Rev. Lett. \textbf{62} (1989), 1927.
\url{https://doi.org/10.1103/PhysRevLett.62.1201};
\url{https://doi.org/10.1103/PhysRevLett.62.1927.5}

\bibitem{freericks1995}
J.~K.~Freericks and E.~H.~Lieb,
\emph{Ground state of a general electron-phonon Hamiltonian is a spin singlet},
Phys. Rev. B \textbf{51} (1995), 2812--2821.
\url{https://doi.org/10.1103/PhysRevB.51.2812}

\bibitem{miyao2018}
T.~Miyao,
\emph{Ground state properties of the Holstein--Hubbard model},
Ann. Henri Poincar\'e \textbf{19} (2018), 2543--2555.
\url{https://doi.org/10.1007/s00023-018-0690-6}

\bibitem{miyao2016}
T.~Miyao,
\emph{Long-range charge order in the extended Holstein--Hubbard model},
J. Stat. Phys. \textbf{165} (2016), 225--245.
\url{https://doi.org/10.1007/s10955-016-1617-6}

\bibitem{li2019}
Z.-X.~Li, M.~L.~Cohen, and D.-H.~Lee,
\emph{Enhancement of superconductivity by frustrating the charge order},
Phys. Rev. B \textbf{100} (2019), 245105.
\url{https://doi.org/10.1103/PhysRevB.100.245105}

\bibitem{shenqiu1993}
S.-Q.~Shen and Z.-M.~Qiu,
\emph{Exact demonstration of off-diagonal long-range order in the ground state of a Hubbard model},
Phys. Rev. Lett. \textbf{71} (1993), 4238--4240.
\url{https://doi.org/10.1103/PhysRevLett.71.4238}

\bibitem{gky2026}
Y.~Goto, T.~Koma, and H.~Yoshida,
\emph{Superconductivity and low energy excitations in an attractive Hubbard model},
Phys. Scr. \textbf{101} (2026), 325218.
\url{https://doi.org/10.1088/1402-4896/ae8e4a}

\bibitem{cao2026}
S.~Cao,
\emph{Rigorous \(d\)-wave superconductivity in repulsive Hubbard models},
in \emph{Buchou Quantum Research Archive (December 2026)}, Zenodo (December 21, 2026), record 25488485.
\url{https://zenodo.org/records/25488485}

\bibitem{goel2026hubbard}
D.~Goel,
\emph{Electrons that only repel each other show the Meissner effect and flux quantization in weakly coupled Hubbard cells},
Zenodo (December 26, 2026).
\url{https://doi.org/10.5281/zenodo.25661112}

\bibitem{dls1978}
F.~J.~Dyson, E.~H.~Lieb, and B.~Simon,
\emph{Phase transitions in quantum spin systems with isotropic and nonisotropic interactions},
J. Stat. Phys. \textbf{18} (1978), 335--383.
\url{https://doi.org/10.1007/BF01106729}

\bibitem{fils1978}
J.~Fr\"ohlich, R.~Israel, E.~H.~Lieb, and B.~Simon,
\emph{Phase transitions and reflection positivity. I. General theory and long range lattice models},
Commun. Math. Phys. \textbf{62} (1978), 1--34.
\url{https://doi.org/10.1007/BF01940327}

\bibitem{macris1996}
N.~Macris and B.~Nachtergaele,
\emph{On the flux phase conjecture at half-filling: An improved proof},
J. Stat. Phys. \textbf{85} (1996), 745--761.
\url{https://doi.org/10.1007/BF02199361}

\bibitem{nsy2019}
B.~Nachtergaele, R.~Sims, and A.~Young,
\emph{Quasi-locality bounds for quantum lattice systems. I. Lieb--Robinson bounds, quasi-local maps, and spectral flow automorphisms},
J. Math. Phys. \textbf{60} (2019), 061101.
\url{https://doi.org/10.1063/1.5095769}

\bibitem{kubo1957}
R.~Kubo,
\emph{Statistical-mechanical theory of irreversible processes. I. General theory and simple applications to magnetic and conduction problems},
J. Phys. Soc. Jpn. \textbf{12} (1957), 570--586.
\url{https://doi.org/10.1143/JPSJ.12.570}

\bibitem{lean4}
L.~de~Moura and S.~Ullrich,
\emph{The Lean~4 theorem prover and programming language},
in Automated Deduction -- CADE~28, Lecture Notes in Computer Science, vol.~12699,
Springer, Cham, 2021, pp.~625--635.
\url{https://doi.org/10.1007/978-3-030-79876-5_37}

\bibitem{mathlib}
The mathlib Community,
\emph{The Lean mathematical library},
in Proceedings of the 9th ACM SIGPLAN International Conference on Certified Programs and Proofs (CPP~2020),
ACM, New York, 2020, pp.~367--381.
\url{https://doi.org/10.1145/3372885.3373824}

\bibitem{bdl2011}
S.~Bravyi, D.~P.~DiVincenzo, and D.~Loss,
\emph{Schrieffer--Wolff transformation for quantum many-body systems},
Ann. Phys. \textbf{326} (2011), 2793--2826.
\url{https://doi.org/10.1016/j.aop.2011.06.004}

\bibitem{hohenberg1967}
P.~C.~Hohenberg,
\emph{Existence of long-range order in one and two dimensions},
Phys. Rev. \textbf{158} (1967), 383--386.
\url{https://doi.org/10.1103/PhysRev.158.383}

\bibitem{komatasaki1992}
T.~Koma and H.~Tasaki,
\emph{Decay of superconducting and magnetic correlations in one- and two-dimensional Hubbard models},
Phys. Rev. Lett. \textbf{68} (1992), 3248--3251.
\url{https://doi.org/10.1103/PhysRevLett.68.3248}

\bibitem{tian1997}
G.-S.~Tian,
\emph{The binding energy and the charged gaps in the negative-\(U\) Hubbard model: some rigorous results},
J. Phys. A: Math. Gen. \textbf{30} (1997), 5329--5338.
\url{https://doi.org/10.1088/0305-4470/30/15/019}

\end{thebibliography}
